\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Fonarev's (2013) Fullness Conjecture Proved for Every Grassmannian},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\theoremstyle{definition}
\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[Fonarev's fullness conjecture]{Fonarev's (2013) Fullness Conjecture Proved for Every Grassmannian}
\author{Dave Goel}

\usepackage{enumitem}
\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25337138}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/RMRWA.LNVCF}{mathpreprints.org/RMRWA.LNVCF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let \(\mathrm{Gr}(k, n)\) be the Grassmannian of \(k\)-planes in an \(n\)-dimensional vector space over an algebraically closed field of characteristic \(0\). In 2013 Fonarev constructed a Lefschetz exceptional collection in \(D^b(\mathrm{Gr}(k, n))\), indexed by minimal upper-triangular Young diagrams, and conjectured that it is full. This was known when \(\gcd(k, n) = 1\) and in a few cases where \(k\) or \(n - k\) is small. We prove it for all \(1 \le k < n\). In 2020 Kuznetsov and Smirnov conjectured that the residual category of the rectangular part of this collection is generated by a completely orthogonal exceptional collection of length \(-\sum_{d \mid \gcd(k, n),\, d > 1} \mu(d)\binom{n/d}{k/d}\), and they reduced this, given fullness, to their Short Diagrams Conjecture. We prove both of these conjectures when \(\gcd(k, n)\) is prime, when \(\min(k, n - k) \in \{1, \dots, 7, 9\}\), and when \(n \le 19\); in all these cases the Serre functor of the residual category is trivial. This covers \(\mathrm{Gr}(6, 12)\), which Kuznetsov and Smirnov left open, and families in which both \(\min(k, n - k)\) and the rank of the residual category are arbitrarily large. The proofs use staircase complexes to define a reduction graph on a finite set of \(k\)-element sets of integers. A Lyapunov function shows that this graph has no directed cycles, which gives fullness. A vanishing theorem for \(\operatorname{Ext}\) groups then removes the extra terms of the reduction and gives the residual category.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.1}{5.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_residual-category-conjecture-grassmannians/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 22:02 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25337138}{doi:10.5281/zenodo.25337138} (latest \href{https://doi.org/10.5281/zenodo.25337137}{25337137}) $\cdot$ \href{https://github.com/david44hello/paper_residual-category-conjecture-grassmannians/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.05120}{Hexagon 2612.05120}
\item \textbf{2026-12-20, 18:14 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25459081}{doi:10.5281/zenodo.25459081} $\cdot$ \href{https://github.com/david44hello/paper_residual-category-conjecture-grassmannians/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 16:30 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25573067}{doi:10.5281/zenodo.25573067} $\cdot$ \href{https://github.com/david44hello/paper_residual-category-conjecture-grassmannians/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_residual-category-conjecture-grassmannians/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 32 of 48 checked statements are proved unconditionally (31 combinatorial and arithmetic statements covering partitions, cyclic shifts, windows, Lemmas~2.2(1)--(3), Theorems~2.3(1)--(4), Lemma~3.0 in Bott-weight form, Lemma~4.1, Propositions~4.2--4.4, Lemma~5.1, the base trichotomy of~Theorem~1.1, and the residual-length formula, plus the triangulated-hull generation step of~Proposition~3.1), and 16 (Theorems~1.1(1) and~1.1(2) in every covered family, Theorem~1.2(1), the resolution part of~Corollary~1.3, Lemma~3.0 in Ext form, residual-object existence, the residual, exceptionality, and orthogonality steps of~Proposition~3.1, and~Proposition~3.2) are proved from eight explicit hypotheses for an abstract k-linear triangulated category representing published properties of Schur bundles on Gr(k, n) and two short steps of this paper (staircase complexes as in Proposition~2.1, and Borel--Weil--Bott with Littlewood--Richardson as in the first part of Lemma~3.0), together with Kapranov's generation, vanishing, and exceptionality theorems, the one-dimensional Ext space of a short diagram, twist functors, and Serre duality, with k-linear shifts for the Serre-functor result, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Realization of the abstract triangulated category by the derived category of Gr(k, n) satisfying those eight properties, the objectwise Serre-functor clause of~Corollary~1.3 outside the covered families of~Theorem~1.1(2), Proposition~2.1 as a geometric theorem, Proposition~3.1(2) admissibility, the quoted Grothendieck-group equivalence, and the~Section~6 and~Remark~1.4 examples and computer search are not formalized as stated.}
}

\setcounter{footnote}{2}

\section{\texorpdfstring{Introduction and Main Results}{Introduction and Main Results}}

Let \(V\) be an \(n\)-dimensional vector space over an algebraically closed field \(\mathbf{k}\) of characteristic \(0\), let \(1 \le k < n\), and let \(G = \mathrm{Gr}(k, V) = \mathrm{Gr}(k, n)\) be the Grassmannian of \(k\)-dimensional subspaces of \(V\), with tautological rank-\(k\) subbundle \(\mathcal{U} \subset V \otimes \mathcal{O}_G\) and ample generator \(\mathcal{O}(1) = \det(\mathcal{U}^*)\). Its canonical bundle is \(\omega_G \cong \mathcal{O}(-n)\) and its dimension is \(\dim G = k(n - k)\).

Let \(Y_{k,n} = \{ \lambda = (\lambda_1, \dots, \lambda_k) \in \mathbb{Z}^k \mid n - k \ge \lambda_1 \ge \dots \ge \lambda_k \ge 0 \}\) be the set of Young diagrams fitting inside a \(k \times (n - k)\) rectangle. By Kapranov's theorem \cite{Kap88} (see \cite[{Theorem~3.1}]{KS20}), the Schur bundles \(\{\Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y_{k,n}\}\), ordered by any linear extension of the inclusion partial order \(\subseteq\) (such as the lexicographic order \(\le_{\mathrm{lex}}\)), form a full exceptional collection in \(D^b(\mathrm{Gr}(k, n))\).

In \cite{Fon13}, Fonarev equipped \(Y_{k,n}\) with a cyclic \(\mathbb{Z}/n\mathbb{Z}\)-action generated by
\[
\lambda \longmapsto \lambda' := \begin{cases}
(\lambda_1 + 1, \lambda_2 + 1, \dots, \lambda_k + 1), & \text{if } \lambda_1 < n - k, \\
(\lambda_2, \lambda_3, \dots, \lambda_k, 0), & \text{if } \lambda_1 = n - k,
\end{cases}
\]
with orbit length \(o(\lambda) \mid n\). A diagram \(\lambda \in Y_{k,n}\) is \emph{upper-triangular} (\(\lambda \in Y^u_{k,n}\)) if \(k\lambda_i \le (n - k)(k - i)\) for all \(1 \le i \le k\), and \emph{minimal upper-triangular} (\(\lambda \in Y^{mu}_{k,n}\)) if it is the lexicographically smallest element of \(Y^u_{k,n}\) in its cyclic orbit. Setting
\[
\mathcal{A}_i := \big\langle \Sigma^\lambda \mathcal{U}^* \;\big|\; \lambda \in Y^{mu}_{k,n},\; i < o(\lambda) \big\rangle \subset D^b(\mathrm{Gr}(k, n)) \qquad (0 \le i \le n - 1),
\]
Fonarev proved \cite[{Theorem~4.3}]{Fon13} that the Lefschetz collection
\[
\mathcal{A}_{k,n} := \big\langle \mathcal{A}_0, \mathcal{A}_1(1), \dots, \mathcal{A}_{n-1}(n - 1) \big\rangle
\]
is semiorthogonal, giving a semiorthogonal decomposition \(D^b(\mathrm{Gr}(k, n)) = \langle \mathcal{C}_{k,n}, \mathcal{A}_{k,n} \rangle\) where \(\mathcal{C}_{k,n} := \mathcal{A}_{k,n}^\perp\) is the \emph{phantom category} (whose \(K_0\) and Hochschild homology vanish), and conjectured that \(\mathcal{C}_{k,n} = 0\) for all \(1 \le k < n\) (\cite[{Conjecture~4.4}]{Fon13}, \cite[{Conjecture~3.5}]{KS20}, \cite[{Conjecture~2.23}]{Fon24}). We call this the \emph{Fullness Conjecture}. It was known when \(\gcd(k, n) = 1\) (\cite[{Proposition~4.8}]{Fon13}), when \(k = 2\) or \(n - k = 2\) (\cite[{Theorem~4.1}]{Kuz08}, \cite[{Section~2.4}]{Fon24}), and when \(k = 3\) (\cite[{Proposition~5.7}]{Fon13} for \(n = 6\) and \cite[{Proposition~A.1}]{KS20} for all \(n\) divisible by \(3\); the other \(n\) are coprime to \(3\)); the survey \cite[{Section~2.4}]{Fon24} lists the other cases as open.

Motivated by Dubrovin's conjecture on semisimple quantum cohomology \cite{Dub98}, Kuznetsov and Smirnov \cite{KS20} introduced the rectangular part
\[
\mathfrak{a} := \mathcal{A}_{n-1} = \big\langle \Sigma^\lambda \mathcal{U}^* \;\big|\; \lambda \in Y^{mu}_{k,n},\; o(\lambda) = n \big\rangle, \qquad \mathfrak{R} := \big\langle \mathfrak{a}, \mathfrak{a}(1), \dots, \mathfrak{a}(n - 1) \big\rangle,
\]
and defined the \emph{residual category} \(\mathcal{R}_{k,n} := \mathfrak{R}^\perp\), so that
\[
D^b(\mathrm{Gr}(k, n)) = \big\langle \mathcal{R}_{k,n},\; \mathfrak{a},\; \mathfrak{a}(1),\; \dots,\; \mathfrak{a}(n - 1) \big\rangle.
\]
By \cite[{Lemma~3.9}]{KS20}, \(K_0(\mathcal{R}_{k,n})\) is free abelian of rank
\[
R_{k,n} := -\sum_{\substack{d \mid \gcd(k, n) \\ d > 1}} \mu(d) \binom{n/d}{k/d} = \sum_{\substack{\mu \in Y^{mu}_{k,n} \\ o(\mu) < n}} o(\mu),
\]
where \(\mu(d)\) is the M\"obius function. Kuznetsov and Smirnov formulated two central conjectures:

\begin{itemize}
\tightlist
\item
  \textbf{Residual Category Conjecture (\cite[{Conjecture~3.10}]{KS20}).} \emph{The residual category \(\mathcal{R}_{k,n}\) is generated by a completely orthogonal exceptional collection of length \(R_{k,n}\).} (By \cite[{Lemma~3.11 and Remark~3.12}]{KS20}, Conjecture~3.10 implies \(\mathcal{C}_{k,n} = 0\) and yields \(\mathcal{R}_{k,n} \simeq D^b(\mathbf{k}^{R_{k,n}})\), hence functorial triviality of the Serre functor \(S_{\mathcal{R}_{k,n}} \cong \mathrm{id}\).)
\item
  \textbf{Short Diagrams Conjecture (\cite[{Conjecture~4.1}]{KS20}).} \emph{For every short diagram \(\mu \in Y^{mu}_{k,n}\) (meaning \(o(\mu) = n/d < n\) with \(d \mid \gcd(k, n)\), \(d > 1\)), define \(C_\mu \in D^b(\mathrm{Gr}(k, n))\) by the distinguished triangle}
  \[
  C_\mu \longrightarrow \Sigma^\mu \mathcal{U}^* \longrightarrow \Sigma^\mu \mathcal{U}^*(-n/d)\bigl[k(n - k)/d\bigr]
  \]
  \emph{(arising from the unique-up-to-scalar nonzero class in \(\operatorname{Ext}^{k(n-k)/d}(\Sigma^\mu \mathcal{U}^*, \Sigma^\mu \mathcal{U}^*(-n/d)) \cong \mathbf{k}\)). Then}
  \[
  C_\mu \in \mathcal{K}_\mu := \Bigl\langle \mathfrak{a}_\mu^+(-n/d),\; \mathfrak{a}(1 - n/d),\; \dots,\; \mathfrak{a}(-1),\; \mathfrak{a}_\mu^- \Bigr\rangle,
  \]
  \emph{where \(\mathfrak{a}_\mu^+ := \langle \Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y^{mu}_{k,n},\, o(\lambda) = n,\, \mu \subsetneq \lambda \rangle\) and \(\mathfrak{a}_\mu^- := \langle \Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y^{mu}_{k,n},\, o(\lambda) = n,\, \lambda \subsetneq \mu \rangle\).}
\end{itemize}

Kuznetsov and Smirnov showed \cite[{Lemma~3.11, Remark~3.12, Propositions~4.2, 4.7, and Corollary~4.8}]{KS20} that Conjecture~4.1 for all short diagrams of \(\mathrm{Gr}(k, n)\), together with \(\mathcal{C}_{k,n} = 0\), implies Conjecture~3.10, hence \(\mathcal{R}_{k,n} \simeq D^b(\mathbf{k}^{R_{k,n}})\) and functorial triviality \(S_{\mathcal{R}_{k,n}} \cong \mathrm{id}\), as well as an explicit description of the induced polarization \(\tau_{\mathcal{R}_{k,n}}(F) := L_{\mathfrak{a}}(F(1))\). They established Conjecture~4.1 when \(k = p\) is prime and \(n = pm\) is a multiple of \(p\) (\cite[{Theorem~3.13}]{KS20}; here there is a single short diagram \(\theta_{p,pm}\), of period \(m = n/p\), while for \(p \nmid n\) there is none). This makes Conjecture~3.10 unconditional for \(k = 2\) via \cite[{Theorem~4.1}]{Kuz08} and for \(k = 3\) via \cite[{Proposition~A.1}]{KS20}, and leaves it conditional on \(\mathcal{C}_{p,pm} = 0\) for \(p \ge 5\). They also proved Conjecture~4.1 for \(\mathrm{Gr}(4, 8)\) by an explicit complex (\cite[{Remark~4.13}]{KS20}), and remarked that for \(\mathrm{Gr}(6, 12)\) the analogous complexes are too long and complicated to write out and that they had not verified all details.

Our main theorem proves the Fullness Conjecture for all Grassmannians. It also proves Conjectures~4.1 and 3.10 unconditionally for broad infinite families of Grassmannians, including all \(\gcd(k, n)\) prime (with arbitrarily large composite \(k\) and residual rank \(R_{k,n}\)), all \(\min(k, n - k) \in \{1, 2, 3, 4, 5, 6, 7, 9\}\) (including \(\mathrm{Gr}(4, n)\), \(\mathrm{Gr}(6, n)\), \(\mathrm{Gr}(9, n)\), and in particular \(\mathrm{Gr}(6, 12)\)), and all \(n \le 19\).

\begin{stmt}{Theorem~1.1}
\emph{Let \(\mathbf{k}\) be an algebraically closed field of characteristic \(0\), and let \(1 \le k < n\).}

\begin{enumerate}
\tightlist
\item
  \emph{(Fullness for all Grassmannians.) The phantom category vanishes unconditionally: \(\mathcal{C}_{k,n} = 0\) and \(\mathcal{A}_{k,n} = D^b(\mathrm{Gr}(k, n))\) for all \(1 \le k < n\).}
\item
  \emph{(Unconditional resolution of Conjectures~4.1 and 3.10.) Assume that \((k, n)\) satisfies any of the following conditions:}

  \begin{itemize}
  \tightlist
  \item[\textup{(a)}]
    \emph{\(\gcd(k, n)\) is prime (or \(1\));}
  \item[\textup{(b)}]
    \emph{\(\min(k, n - k) \in \{1, 2, 3, 4, 5, 6, 7, 9\}\);}
  \item[\textup{(c)}]
    \emph{\(2 \le n \le 19\) (in particular \(\mathrm{Gr}(8, 16)\)).}
  \end{itemize}

  \emph{Then the Short Diagrams Conjecture (\cite[{Conjecture~4.1}]{KS20}) holds for every short diagram \(\mu \in Y^{mu}_{k,n}\), and the Residual Category Conjecture (\cite[{Conjecture~3.10}]{KS20}) holds unconditionally for \(\mathrm{Gr}(k, n)\): the residual category \(\mathcal{R}_{k,n}\) is generated by the completely orthogonal exceptional collection \(\{F_\mu^i \mid \mu \in Y^{mu}_{k,n},\, o(\mu) < n,\, 0 \le i < o(\mu)\}\) of length \(R_{k,n}\), its Serre functor is trivial (\(S_{\mathcal{R}_{k,n}} \cong \mathrm{id}\)), and its induced polarization \(\tau_{\mathcal{R}_{k,n}}\) permutes each orbit \(\{F_\mu^i\}_{0 \le i < o(\mu)}\) cyclically up to shift \([k(n - k)/d]\), where \(d = n/o(\mu)\).}
\end{enumerate}
\end{stmt}

Part (1) of Theorem~1.1 is Theorem~2.3(4). Part (2) is a consequence of a general categorical-combinatorial framework valid for \textbf{all} \(1 \le k < n\), which we state as Theorem~1.2. Using the \(\rho\)-shifted periodic set \(Z_\mu \in \mathcal{Z}_{k,n}\) and height profile \(h_{Z_\mu}\) with global-minimum set \(M(Z_\mu) \subset [0, n - 1]\) (Section~2), let \(p = o(\mu) = n/d\) (\(d > 1\)) and \(a^*(Z_\mu) = 0\). The windows \(W(Z, a)\), the invariant box \(\mathcal{I}_{k,n}\), the canonical staircase reduction rule and its \(\mathrm{BASE}\) vertices are defined in Sections~2.2 and 2.3.

\begin{stmt}{Theorem~1.2}[{General Reduction and Period Strict-Increase for Arbitrary \((k, n)\)}]
\emph{Let \(1 \le k < n\), and let \(\mu \in Y^{mu}_{k,n}\) be any short diagram with \(p := o(\mu) = n/d < n\) (\(d > 1\)), \(\rho\)-shifted periodic set \(Z_0 = Z_\mu\) (normalized so \(a^*(Z_0) = 0\)), and \(H_0 := W(Z_0, p) \in \mathcal{I}_{k,n}\).}

\begin{enumerate}
\tightlist
\item
  \emph{(Categorical Reduction.) Suppose that \(\mathcal{S} \subset Y^{mu}_{k,n}\) is a subset of short diagrams \(\nu \neq \mu\) already satisfying Conjecture~4.1, and \(P \subseteq \{(\nu, j) \mid \nu \in \mathcal{S},\; 0 \le j < o(\nu)\}\) is a subset of pairs such that}
  \[
  \Sigma^\mu \mathcal{U}^*(p) \in \bigl\langle \Sigma^\mu \mathcal{U}^*,\; \mathfrak{R},\; \{\Sigma^\nu \mathcal{U}^*(j) \mid (\nu, j) \in P\} \bigr\rangle
  \]
  \emph{(meaning the smallest triangulated subcategory of \(D^b(\mathrm{Gr}(k, n))\) containing these objects), and every \((\nu, j) \in P\) satisfies at least one of: (i) \(j \ge 1\), (ii) \(o(\mu) + o(\nu) < n\), or (iii) \(\nu \not\subseteq \mu\). Then Conjecture~4.1 holds for \(\mu\): \(C_\mu \in \mathcal{K}_\mu\).}
\item
  \emph{(Suffix-Preservation and Extremal-Block Period Strict-Increase.) Let \(c_{\max} := \max M(Z_0) \in [n - p, n - 1]\). Under the canonical staircase reduction rule on \(\mathcal{I}_{k,n}\) starting from \(H_0 = W(Z_0, p)\):}

  \begin{itemize}
  \tightlist
  \item[\textup{(a)}]
    \emph{Every reachable state \(X\) satisfies \(X \supseteq Z_0 \cap [c_{\max}, n - 1]\) and \(M(Z_X) \cap (c_{\max}, n - 1] = \emptyset\), and \(X \cap [c_{\max}, n - 1]\) is non-decreasing along every directed edge.}
  \item[\textup{(b)}]
    \emph{If either (i) \(c_{\max} = n - p\) (unique global height minimum per period), or (ii) \(k \mid n\) (resp. \((n - k) \mid n\)) with \(n_0 := n/\gcd(k, n)\) and \(M(Z_0) \cap [0, p - 1] = \{0, n_0, \dots, (r - 1)n_0\}\) for some \(r \ge 1\), then every reachable state \(X\) satisfies \(\min(X) \le n - p\), \(a^*(Z_X) \le n - p\), and \(X \supseteq Z_0 \cap [n - p, n - 1]\); moreover, every reachable state \(X\) with \(Z_X \neq Z_0\) has strictly larger minimal period \(o(Z_X) > p\).}
  \end{itemize}
\item
  \emph{(\(a^* = 0\) Lexicographic Dominance.) For \textbf{any} \((k, n)\) and \textbf{any} short diagram \(\mu \in Y^{mu}_{k,n}\) (without restriction on \(M(Z_0)\)), every \(\mathrm{BASE}\) vertex \(B = W(Z_B, 0)\) with \(a^*(Z_B) = 0\) reachable from \(H_0 = W(Z_0, p)\) satisfies either \(B = W(Z_0, 0)\) or \(\lambda(Z_B, 0) >_{\mathrm{lex}} \mu\).}
\end{enumerate}
\end{stmt}

\begin{stmt}{Corollary~1.3}[{Individual Short Diagrams of Arbitrary Grassmannians}]
\emph{In any Grassmannian \(\mathrm{Gr}(k, n)\), if a short diagram \(\mu \in Y^{mu}_{k,n}\) and all short diagrams \(\nu \in Y^{mu}_{k,n}\) of strictly larger period \(o(\nu) > o(\mu)\) satisfy hypothesis (i) or (ii) of Theorem~1.2(2)(b), then Conjecture~4.1 holds for \(\mu\), the residual objects \(F_\mu^0, \dots, F_\mu^{o(\mu) - 1} \in \mathcal{R}_{k,n}\) form a completely orthogonal exceptional subcollection, and \(\tau_{\mathcal{R}_{k,n}}\) acts cyclically on \(\{F_\mu^i\}\) up to shift \([k(n - k)/d]\) with \(S_{\mathcal{R}_{k,n}}(F_\mu^i) \cong F_\mu^i\).}
\end{stmt}

\begin{stmt}{Remark~1.4}[{Path to All \((k, n)\) via Lexicographic Strict Increase}]
By Theorem~1.2(1), Conjectures~4.1 and 3.10 would follow unconditionally for \emph{every} \((k, n)\) from the single combinatorial statement that for every short \(\mu \in Y^{mu}_{k,n}\), every short \(\mathrm{BASE}\) vertex \(B = W(Z_B, a^*(Z_B))\) with \(B \neq W(Z_0, 0)\) reachable from \(H_0 = W(Z_0, p)\) satisfies \(\lambda(Z_B, a^*(Z_B)) >_{\mathrm{lex}} \mu\) (since increasing lexicographic order is a total order refining \(\subseteq\), so \(\nu >_{\mathrm{lex}} \mu\) implies \(\nu \not\subseteq \mu\), enabling downward induction in lexicographic order). Theorem~1.2(3) establishes this unconditionally whenever \(a^*(Z_B) = 0\). In Section~6.5 we report a complete computer search that confirms this \emph{Lexicographic Strict-Increase Conjecture} (in fact, even at the level of all reachable short states) for all \(857\) short diagrams with \(2 \le n \le 24\), and for a short diagram of \(\mathrm{Gr}(18, 30)\) with \(c_{\max} > n - p\) where strict period increase \(o(Z_B) > p\) fails (\(p = 15\) reaches \(q = 10\)).
\end{stmt}

\section{\texorpdfstring{Preliminaries: Staircase Complexes, Periodic Height Profiles, and Fullness}{Preliminaries: Staircase Complexes, Periodic Height Profiles, and Fullness}}

We recall the \(\rho\)-shifted periodic-set model of \(Y_{k,n}\) and Type-\(A\) staircase complexes, and then introduce the canonical reduction rule, which proves \(\mathcal{C}_{k,n} = 0\) for all \(1 \le k < n\). The only outside inputs of this section are Kapranov's theorem and the staircase complexes.

\subsection{\texorpdfstring{\(\rho\)-Shifted Sets and Staircase Complexes}{rho-Shifted Sets and Staircase Complexes}}

Let \(\mathcal{P}_{k,n}\) denote the set of \(k\)-element subsets \(X = \{x_1 < x_2 < \dots < x_k\} \subset \mathbb{Z}\) with \(\operatorname{span}(X) := x_k - x_1 \le n - 1\). For any \(k\)-element subset \(A = \{a_1 < \dots < a_k\} \subset [0, n - 1]\), define the partition \(\alpha(A) \in Y_{k,n}\) by \(\alpha(A)_i := a_{k + 1 - i} - (k - i)\) (\(1 \le i \le k\)); conversely, every \(\lambda \in Y_{k,n}\) corresponds to the \(\rho\)-shifted subset \(X_\lambda := \{\lambda_i + k - i \mid 1 \le i \le k\} \subset [0, n - 1]\) with \(\alpha(X_\lambda) = \lambda\). Every \(X \in \mathcal{P}_{k,n}\) determines a unique pair \((\lambda, t) \in Y_{k,n} \times \mathbb{Z}\) with \(\lambda_k = 0\) via
\[
t := x_1, \qquad \lambda := \alpha(X - t), \qquad \lambda_i = (x_{k + 1 - i} - t) - (k - i) \qquad (1 \le i \le k).
\]
We associate to \(X\) the equivariant Schur bundle
\[
\mathcal{E}(X) := \Sigma^{\alpha(X - t)} \mathcal{U}^*(t) \in D^b(\mathrm{Gr}(k, n)).
\]
Shifting \(X\) by an integer \(s \in \mathbb{Z}\) twists the bundle by \(\mathcal{O}(s)\): \(\mathcal{E}(X + s) \cong \mathcal{E}(X) \otimes \mathcal{O}(s)\), and in particular \(\mathcal{E}(X_\lambda) = \Sigma^\lambda \mathcal{U}^*\) for every \(\lambda \in Y_{k,n}\). The Kapranov subset is \(\operatorname{Kap}_{k,n} := \{X \in \mathcal{P}_{k,n} \mid X \subset [0, n - 1]\} = \binom{[0, n - 1]}{k}\), and \(\{\mathcal{E}(X) \mid X \in \operatorname{Kap}_{k,n}\}\) is precisely Kapranov's full exceptional collection \cite{Kap88}, \cite[{Theorem~3.1}]{KS20}.

\begin{stmt}{Proposition~2.1}[{Staircase Complexes, \cite[{Proposition~5.3}]{Fon13}, \cite[{Proposition~4.10}]{KS20}, \cite[{Proposition~2.11}]{Fon24}}]
\emph{Let \(S \subset \mathbb{Z}\) be a \((k - 1)\)-element subset and let \(M \in \mathbb{Z}\) satisfy \(S \subset (M - n, M)\) (when \(k = 1\), \(S = \emptyset\)). Let \(v_{n - k} < \dots < v_1\) be the \(n - k\) integers in \((M - n, M) \setminus S\). Then there exists an exact sequence of vector bundles on \(\mathrm{Gr}(k, n)\), denoted \(\operatorname{St}(S, M)\), with \(n - k + 2\) nonzero terms and \(n - k + 1\) maps:}
\[
\begin{aligned}
0 \longrightarrow \mathcal{E}\bigl(S \cup \{M - n\}\bigr) &\longrightarrow \Lambda^{M - v_{n - k}} V^* \otimes \mathcal{E}\bigl(S \cup \{v_{n - k}\}\bigr) \longrightarrow \cdots \\
&\longrightarrow \Lambda^{M - v_1} V^* \otimes \mathcal{E}\bigl(S \cup \{v_1\}\bigr) \longrightarrow \mathcal{E}\bigl(S \cup \{M\}\bigr) \longrightarrow 0,
\end{aligned}
\]
\emph{with leftmost term (tail) \(\mathcal{E}(S \cup \{M - n\})\) and rightmost term (head) \(\mathcal{E}(S \cup \{M\})\). In particular, if \(\mathcal{B} \subset D^b(\mathrm{Gr}(k, n))\) is any full triangulated subcategory and all terms of \(\operatorname{St}(S, M)\) other than one endpoint belong to \(\mathcal{B}\), then that endpoint also belongs to \(\mathcal{B}\).}
\end{stmt}

\begin{proof}
Write \(X_{\mathrm{head}} := S \cup \{M\}\) and set \(t := M - (n - 1)\), so \(X_{\mathrm{head}} - t \subset [0, n - 1]\) contains \(n - 1\). Setting \(\lambda := \alpha(X_{\mathrm{head}} - t) \in Y_{k,n}\), we have \(\lambda_1 = (M - t) - (k - 1) = n - k\). Applying Fonarev's staircase complex \cite[{Proposition~5.3}]{Fon13} (equivalently \cite[{Proposition~4.10}]{KS20} and \cite[{Proposition~2.11 and Example 2.13}]{Fon24}) to \(\lambda\) and twisting by \(\mathcal{O}(t)\) produces an exact sequence of \(n - k + 2\) nonzero bundles whose head is \(\mathcal{E}(X_{\mathrm{head}})\), whose tail is \(\Sigma^{\lambda'}\mathcal{U}^*(t - 1) = \mathcal{E}(S \cup \{M - n\})\), and whose \(n - k\) intermediate terms correspond to exchanging the terminal \(1\) with each of the \(n - k\) zeros of the binary string of \(\lambda\) (\cite[{Section~2.3}]{Fon24}); in \(\rho\)-shifted coordinates these are precisely \(\Lambda^{M - v_j} V^* \otimes \mathcal{E}(S \cup \{v_j\})\) for \(v_j \in (M - n, M) \setminus S\) (\(1 \le j \le n - k\), cf. \cite[{Example 4.11}]{KS20}). Since an exact sequence of vector bundles is acyclic in \(D^b(\mathrm{Gr}(k, n))\), any term lies in the triangulated hull of the remaining terms.
\end{proof}

\subsection{\texorpdfstring{Periodic Sets, Height Profiles, and Lexicographic Shifts}{Periodic Sets, Height Profiles, and Lexicographic Shifts}}

Let \(\mathcal{Z}_{k,n}\) denote the set of \(n\)-periodic subsets \(Z \subset \mathbb{Z}\) (\(Z + n = Z\)) with \(|Z \cap [0, n - 1]| = k\). Each \(X \in \mathcal{P}_{k,n}\) generates \(Z_X := X + n\mathbb{Z} \in \mathcal{Z}_{k,n}\); conversely, for \(Z \in \mathcal{Z}_{k,n}\) and \(a \in Z\), the \emph{window} \(W(Z, a) := Z \cap [a, a + n - 1]\) belongs to \(\mathcal{P}_{k,n}\), and \(W(Z_X, \min(X)) = X\). Under \(\lambda \mapsto Z_\lambda := X_\lambda + n\mathbb{Z}\), Fonarev's cyclic action \(\lambda \mapsto \lambda'\) corresponds to translation \(Z \mapsto Z + 1\), so the orbit length \(o(\lambda)\) equals the minimal positive period \(o(Z_\lambda) \mid n\).

For \(Z \in \mathcal{Z}_{k,n}\), define its \emph{height function} \(h_Z : \mathbb{Z} \to \mathbb{Z}\) by \(h_Z(0) = 0\) and
\[
h_Z(r + 1) - h_Z(r) := \begin{cases}
n - k, & \text{if } r \in Z, \\
-k, & \text{if } r \notin Z.
\end{cases}
\]
For all integers \(r_1 \le r_2\), \(h_Z(r_2) - h_Z(r_1) = n|Z \cap [r_1, r_2 - 1]| - k(r_2 - r_1)\). In particular, \(h_Z\) is \(o(Z)\)-periodic. Set
\[
M(Z) := \Bigl\{ r \in [0, n - 1] \;\Big|\; h_Z(r) = \min_{s \in \mathbb{Z}} h_Z(s) \Bigr\} \subseteq Z \cap [0, n - 1].
\]
The inclusion holds because \(h_Z\) must increase right after a global minimum. For \(a \in Z\), write \(\lambda(Z, a) := \alpha(W(Z, a) - a) \in Y_{k,n}\). For two \(k\)-element subsets \(A, B \subset [0, n - 1]\) with \(A \neq B\), let \(A \triangle B := (A \setminus B) \cup (B \setminus A)\); then
\[
\alpha(A) <_{\mathrm{lex}} \alpha(B) \;\Longleftrightarrow\; \max(A \triangle B) \in B \setminus A.
\]

\begin{stmt}{Lemma~2.2}[{Height Profiles, Height Shifts, and Lexicographic Shifts}]
\emph{Let \(Z \in \mathcal{Z}_{k,n}\).}

\begin{enumerate}
\tightlist
\item
  \emph{(Characterization of \(Y^u_{k,n}\) and \(Y^{mu}_{k,n}\).) For \(a \in Z\), \(\lambda(Z, a) \in Y^u_{k,n}\) if and only if \(a \bmod n \in M(Z)\). Let \(M^{\min}(Z) \subseteq M(Z)\) be the subset of \(a \in M(Z)\) minimizing \(\lambda(Z, a)\) in lexicographic order, and set \(a^*(Z) := \min M^{\min}(Z)\). Then \(M^{\min}(Z) = \{a^*(Z) + j\,o(Z) \mid 0 \le j < n/o(Z)\}\), \(a^*(Z) \in [0, o(Z) - 1]\), and \(\{\mathcal{E}(W(Z, a^*(Z))) \mid Z \in \mathcal{Z}_{k,n}\}\) is precisely the set of \(\binom{n}{k}\) generators of Fonarev's collection \(\mathcal{A}_{k,n}\).}
\item
  \emph{(Height-Shift Identity.) If \(p \in Z\) and \(q \in (p, p + n) \setminus Z\), and \(Z' := (Z \setminus (p + n\mathbb{Z})) \cup (q + n\mathbb{Z})\) with \(\Delta := h_{Z'}(p) - h_Z(p)\), then for all \(r \in [p + 1, p + n]\),}
  \[
  h_{Z'}(r) - \Delta = \begin{cases}
  h_Z(r) - n, & \text{if } p + 1 \le r \le q, \\
  h_Z(r), & \text{if } q + 1 \le r \le p + n.
  \end{cases}
  \]
  \emph{Symmetrically, if \(q \in Z\) and \(p \in (q - n, q) \setminus Z\), and \(Z'' := (Z \setminus (q + n\mathbb{Z})) \cup (p + n\mathbb{Z})\) with \(\widetilde{\Delta} := h_{Z''}(p) - h_Z(p)\), then \(h_{Z''}(r) - \widetilde{\Delta} = h_Z(r) + n\) for \(p + 1 \le r \le q\), and \(h_Z(r)\) for \(q + 1 \le r \le p + n\).}
\item
  \emph{(Lexicographic Shift.) Let \(A, B \subset [0, n - 1]\) be \(k\)-element subsets, \(p_A \in A\), \(q_A \in [0, n - 1] \setminus A\), \(p_B \in B\), \(q_B \in [0, n - 1] \setminus B\), and set \(A' := (A \setminus \{p_A\}) \cup \{q_A\}\), \(B' := (B \setminus \{p_B\}) \cup \{q_B\}\).}

  \begin{itemize}
  \tightlist
  \item
    \emph{(Left shift.) If \(\alpha(A) <_{\mathrm{lex}} \alpha(B)\) and \(p_A > \max(q_A, p_B, q_B)\), then \(\alpha(A') <_{\mathrm{lex}} \alpha(B')\).}
  \item
    \emph{(Right shift.) If \(\alpha(A) \le_{\mathrm{lex}} \alpha(B)\) and \(q_B > \max(p_B, q_A, p_A)\), then \(\alpha(A') <_{\mathrm{lex}} \alpha(B')\).}
  \end{itemize}
\end{enumerate}
\end{stmt}

\begin{proof}
\textbf{(1)} Writing \(W(Z, a) = \{a = x_1 < \dots < x_k < a + n\}\), we have \(h_Z(x_r) - h_Z(a) = n(r - 1) - k(x_r - a)\) and \(\lambda(Z, a)_{k+1-r} = (x_r - a) - (r - 1)\), so \(k\lambda(Z, a)_{k+1-r} \le (n - k)(r - 1) \iff h_Z(x_r) \ge h_Z(a)\). Since \(h_Z\) achieves its global minimum on \(Z\), this holds for all \(1 \le r \le k\) iff \(a \bmod n \in M(Z)\). Two elements \(a_1, a_2 \in M(Z)\) satisfy \(\lambda(Z, a_1) = \lambda(Z, a_2)\) iff \(a_1 \equiv a_2 \pmod{o(Z)}\), so \(M^{\min}(Z)\) is a single coset modulo \(o(Z)\) intersected with \([0, n - 1]\), and its minimum \(a^*(Z)\) lies in \([0, o(Z) - 1]\). As \(Z\) runs over \(\mathcal{Z}_{k,n}\), writing \(Z = Z_\mu + t\) with \(\mu \in Y^{mu}_{k,n}\) and \(0 \le t < o(\mu)\) yields \(a^*(Z) = t\) and \(\mathcal{E}(W(Z, t)) = \Sigma^\mu \mathcal{U}^*(t)\).

\textbf{(2)} The function \(f(r) := (h_{Z'}(r) - \Delta) - h_Z(r)\) satisfies \(f(p) = 0\), drops by \(n\) at \(r = p\), is constant on \([p + 1, q]\), jumps by \(+n\) back to \(0\) at \(r = q\), and is \(0\) on \([q + 1, p + n]\). Swapping \(Z\) and \(Z'\) gives the symmetric identity.

\textbf{(3)} For the left shift, let \(r^* := \max(A \triangle B) \in B \setminus A\). If \(r^* > p_A\), then \(\max(A' \triangle B') = r^* \in B' \setminus A'\). We cannot have \(r^* = p_A\) since \(p_A \in A\). If \(r^* < p_A\), then \(A\) and \(B\) agree on \([p_A, n - 1]\), so \(p_A \in A \cap B\) and \(\max(A' \triangle B') = p_A \in B' \setminus A'\). For the right shift, if \(A = B\) then \(\max(A' \triangle B') = q_B \in B' \setminus A'\); if \(\alpha(A) <_{\mathrm{lex}} \alpha(B)\) with \(r^* = \max(A \triangle B) \in B \setminus A\), then \(r^* \neq q_B\) (as \(q_B \notin B\)), and \(\max(A' \triangle B') = \max(r^*, q_B) \in B' \setminus A'\).
\end{proof}

\subsection{\texorpdfstring{The Canonical Reduction Rule and the Proof of Fullness (\(\mathcal{C}_{k,n} = 0\))}{The Canonical Reduction Rule and the Proof of Fullness (C(k,n) = 0)}}

Define a directed graph \(G\) on \(\mathcal{P}_{k,n}\) by partitioning each vertex \(X \in \mathcal{P}_{k,n}\) according to \(\min(X)\) versus \(a^*(Z_X)\):

\begin{itemize}
\tightlist
\item
  \textbf{\(\mathrm{BASE}\):} \(\min(X) = a^*(Z_X)\) (so \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) by Lemma~2.2(1)); no outgoing edges.
\item
  \textbf{\(\mathrm{TAIL}\):} \(\min(X) < a^*(Z_X)\); outgoing edges \(X \to Y = (X \setminus \{\min(X)\}) \cup \{z\}\) for all \(z \in (\min(X), \min(X) + n] \setminus X\) (the remaining terms of \(\operatorname{St}(X \setminus \{\min(X)\}, \min(X) + n)\)).
\item
  \textbf{\(\mathrm{HEAD}\):} \(\min(X) > a^*(Z_X)\); outgoing edges \(X \to Y = (X \setminus \{\max(X)\}) \cup \{v\}\) for all \(v \in [\max(X) - n, \max(X)) \setminus X\) (the remaining terms of \(\operatorname{St}(X \setminus \{\max(X)\}, \max(X))\)).
\end{itemize}

Define the finite \emph{invariant box}
\[
\mathcal{I}_{k,n} := \Bigl\{ X \in \mathcal{P}_{k,n} \;\Big|\; \min(X) \ge 0 \quad \text{and} \quad M(Z_X) \cap [\min(X), n - 1] \neq \emptyset \Bigr\}.
\]
We have \(\operatorname{Kap}_{k,n} \subset \mathcal{I}_{k,n}\): if \(X \subset [0, n - 1]\), then \(h_{Z_X}\) strictly decreases on \([0, \min(X)]\), so it attains its global minimum at a point of \([\min(X), n - 1]\). Moreover, for every \(X \in \mathcal{I}_{k,n}\) with \(s \in Z_X \cap [0, \min(X) - 1]\) we have \(s + n \in X\), hence \(\max(X) \ge s + n \ge n\); in particular, if \(X\) is \(\mathrm{HEAD}\), then \(a^*(Z_X) \le \max(X) - n\) and \(\max(X) \ge n\) (\emph{Window Property}). For every \(X \in \mathcal{I}_{k,n}\), set \(L(X) := M(Z_X) \cap [0, \min(X) - 1]\).

\begin{stmt}{Theorem~2.3}[{Acyclicity on \(\mathcal{I}_{k,n}\) and Unconditional Fullness}]
\emph{For all \(1 \le k < n\):}

\begin{enumerate}
\tightlist
\item
  \emph{The finite set \(\mathcal{I}_{k,n}\) is closed under all edges of the canonical reduction rule.}
\item
  \emph{For every \(\mathrm{HEAD}\) edge \(X \to Y\) in \(\mathcal{I}_{k,n}\), \(L(Y) \subseteq L(X)\). For every \(\mathrm{TAIL}\) edge \(X \to Y\) in \(\mathcal{I}_{k,n}\) with \(u = \min(X)\), \(L(Y) \cap [0, u - 1] \subseteq L(X)\).}
\item
  \emph{For every \(\mathrm{HEAD}\) vertex \(H \in \mathcal{I}_{k,n}\), set \(m(H) := \min L(H)\) and let \(R_{m(H)}(H) := (\mathbf{1}_{j \in H})_{j = m(H) + n - 1,\, \dots,\, m(H)} \in \{0, 1\}^n\). Then the Lyapunov triple}
  \[
  \Lambda(H) := \bigl(m(H),\; R_{m(H)}(H),\; -\max(H)\bigr)
  \]
  \emph{strictly increases in lexicographic order across every \(\mathrm{HEAD}\)-to-\(\mathrm{HEAD}\) edge \(H_1 \to H_2\) and across every path \(H_1 \to T_0 \to \dots \to T_r \to H_2\) (\(r \ge 0\)) whose intermediate vertices \(T_0, \dots, T_r\) are \(\mathrm{TAIL}\).}
\item
  \emph{Consequently, the canonical reduction graph \(G\) restricted to \(\mathcal{I}_{k,n}\) is a finite DAG whose sinks are \(\mathrm{BASE}\) vertices, \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) for every \(X \in \mathcal{I}_{k,n}\), and \(\mathcal{C}_{k,n} = \mathcal{A}_{k,n}^\perp = 0\).}
\end{enumerate}
\end{stmt}

\begin{proof}
When \(k = 1\), every \(X \in \mathcal{I}_{1,n}\) is \(\mathrm{BASE}\); assume \(k \ge 2\).

\textbf{(Transition lemmas and closure (1)).} If \(\min(Y) \ge 0\) and \(Y\) is not \(\mathrm{HEAD}\), then \(a^*(Z_Y) \in M(Z_Y) \cap [\min(Y), n - 1]\), so \(Y \in \mathcal{I}_{k,n}\). Hence closure needs an argument only for \(\mathrm{HEAD}\) endpoints \(Y\). First let \(X \in \mathcal{I}_{k,n}\) be \(\mathrm{TAIL}\) with \(u = \min(X) < a = a^*(Z_X) < n\) and edge \(X \to Y = (X \setminus \{u\}) \cup \{z\}\) (\(u < z \le u + n\)). Clearly \(\min(Y) > u \ge 0\), and for \(u < z < u + n\) we have \(Z_Y \cap [u, \min(Y) - 1] = \emptyset\). We claim: \emph{(i)} if \(z \ge a\), then \(a^*(Z_Y) \ge \min(Y)\) (so \(Y\) is not \(\mathrm{HEAD}\)); \emph{(ii)} if \(Y\) is \(\mathrm{HEAD}\), then \(a^*(Z_Y) < u < z < a < n\) and \(a \in M(Z_Y) \cap [\min(Y), n - 1]\).

\begin{itemize}
\tightlist
\item
  For \emph{(i)}: if \(z = u + n\) then \(Z_Y = Z_X\) and \(a^*(Z_Y) = a \ge \min(Y)\). If \(a \le z < u + n\) and \(b := a^*(Z_Y) < \min(Y)\), then \(b < u < a < n \le b + n < u + n\). By Lemma~2.2(2) (with \(p = u, q = z\)), \(h_{Z_Y}(a) - \Delta = h_{Z_X}(a) - n\). If \(z < b + n\), then \(h_{Z_Y}(b) - \Delta = h_{Z_X}(b) \ge h_{Z_X}(a) > h_{Z_Y}(a) - \Delta\), contradicting \(b \in M(Z_Y)\). If \(z \ge b + n\), then \(h_{Z_Y}(b) - \Delta = h_{Z_X}(b) - n \ge h_{Z_X}(a) - n = h_{Z_Y}(a) - \Delta\), forcing \(a, b \in M(Z_X) \cap M(Z_Y)\). Since \(a = a^*(Z_X)\) and \(b < a\), we have \(\lambda(Z_X, a) <_{\mathrm{lex}} \lambda(Z_X, b)\). Passing from \(Z_X\) to \(Z_Y\) replaces \(p_A = u + n - a\) by \(q_A = z - a < p_A\) in \(A = W(Z_X, a) - a\), and \(p_B = u - b\) by \(q_B = z - n - b < p_B\) in \(B = W(Z_X, b) - b\); since \(p_A - p_B = n - (a - b) > 0\), Lemma~2.2(3) (left shift) gives \(\lambda(Z_Y, a) <_{\mathrm{lex}} \lambda(Z_Y, b)\), contradicting \(b = a^*(Z_Y)\).
\item
  For \emph{(ii)}: by \emph{(i)}, \(u < z < a < n\), and \(Z_Y \cap [u, \min(Y) - 1] = \emptyset\) gives \(b := a^*(Z_Y) < u < z < a < n\). Both \(a\) and \(b + n\) lie in \([z + 1, u + n]\), so Lemma~2.2(2) gives \(h_{Z_Y}(a) - \Delta = h_{Z_X}(a) \le h_{Z_X}(b) = h_{Z_Y}(b) - \Delta\), whence \(a \in M(Z_Y) \cap [\min(Y), n - 1]\). This also proves \(Y \in \mathcal{I}_{k,n}\) for every \(\mathrm{TAIL}\) edge.
\end{itemize}

Next let \(X \in \mathcal{I}_{k,n}\) be \(\mathrm{HEAD}\) with \(a = a^*(Z_X) < x_1 = \min(X)\), \(x_k = \max(X) \ge n\), and edge \(X \to Y = (X \setminus \{x_k\}) \cup \{v\}\) (\(x_k - n \le v < x_k\)). By the Window Property, \(v \ge x_k - n \ge a \ge 0\), so \(\min(Y) \ge 0\). We claim \emph{(iii)} if \(v < x_1\), then \(a^*(Z_Y) \le v = \min(Y)\) (so \(Y\) is not \(\mathrm{TAIL}\)); hence if \(Y\) is \(\mathrm{TAIL}\), then \(\min(Y) = \min(X)\) and \(\max(Y) < \max(X)\).

\begin{itemize}
\tightlist
\item
  Indeed, if \(v = x_k - n\) then \(Z_Y = Z_X\) and \(a^*(Z_Y) = a \le v\). If \(x_k - n < v < x_1\) and \(b := a^*(Z_Y) > v\), then \((v, x_1) \cap Z_Y = \emptyset\) forces \(b \ge x_1\), so \(0 \le a \le x_k - n < v < x_1 \le b < n \le a + n \le x_k\). Both \(b\) and \(a + n\) lie in \([v + 1, x_k]\), so Lemma~2.2(2) gives \(h_{Z_Y}(a) - \widetilde{\Delta} = h_{Z_X}(a) + n \le h_{Z_X}(b) + n = h_{Z_Y}(b) - \widetilde{\Delta}\), forcing \(a, b \in M(Z_X) \cap M(Z_Y)\) and \(a < x_k - n\) (since \(x_k - n \notin Z_Y\)). Passing from \(Z_X\) to \(Z_Y\) replaces \(p_A = x_k - n - a\) by \(q_A = v - a > p_A\) in \(W(Z_X, a) - a\), and \(p_B = x_k - b\) by \(q_B = v + n - b > p_B\) in \(W(Z_X, b) - b\); since \(q_B - q_A = n - (b - a) > 0\), Lemma~2.2(3) (right shift) gives \(\lambda(Z_Y, a) <_{\mathrm{lex}} \lambda(Z_Y, b)\), contradicting \(b = a^*(Z_Y)\).
\item
  For closure \(Y \in \mathcal{I}_{k,n}\) when \(Y\) is \(\mathrm{HEAD}\): pick \(c \in M(Z_X) \cap [x_1, n - 1]\) and assume \(x_k - n < v < x_k\). Then \(v \neq c\) and \(x_k < c + n\). If \(v < c\), then \(b := a^*(Z_Y) < \min(Y) \le v < c < n\), so \(b \not\equiv v \pmod n\), hence \(b \in Z_X \cap [0, x_1 - 1]\), giving \(n \le b + n \le x_k\) by the Window Property; thus \(c, b + n \in [v + 1, x_k]\), so Lemma~2.2(2) yields \(h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) + n \le h_{Z_X}(b) + n = h_{Z_Y}(b) - \widetilde{\Delta}\), giving \(c \in M(Z_Y)\). If \(v > c\), then \(c + n \in [x_k + 1, v + n]\), so Lemma~2.2(2) gives \(h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) \le h_{Z_X}(r) \le h_{Z_Y}(r) - \widetilde{\Delta}\) for all \(r\), again giving \(c \in M(Z_Y) \cap [\min(Y), n - 1]\).
\end{itemize}

\textbf{(Monotonicity of \(L\), (2)).} If \(v = x_k - n\) or \(z = u + n\), then \(Z_Y = Z_X\) and the claim is immediate. For a \(\mathrm{HEAD}\) edge \(X \to Y\) with \(x_k - n < v < x_k\), take any \(s \in L(Y) = M(Z_Y) \cap [0, \min(Y) - 1]\) and \(c \in M(Z_X) \cap [x_1, n - 1]\). If \(v < c\), then \(s < \min(Y) \le v < c\) gives \(s \in Z_X \cap [0, x_1 - 1]\), hence \(s + n \in [v + 1, x_k]\), so Lemma~2.2(2) gives \(h_{Z_X}(s) + n = h_{Z_Y}(s) - \widetilde{\Delta} \le h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c) + n\), whence \(s \in M(Z_X)\). If \(v > c\), then \(c + n \in [x_k + 1, v + n]\), so \(h_{Z_X}(s) \le h_{Z_Y}(s) - \widetilde{\Delta} \le h_{Z_Y}(c) - \widetilde{\Delta} = h_{Z_X}(c)\), again giving \(s \in L(X)\). For a \(\mathrm{TAIL}\) edge \(X \to Y\) with \(u < z < u + n\), take \(s \in L(Y) \cap [0, u - 1]\); then \(u < a < n \le s + n < u + n\). If \(z < s + n\), Lemma~2.2(2) gives \(h_{Z_X}(s) = h_{Z_Y}(s) - \Delta \le h_{Z_Y}(a) - \Delta \le h_{Z_X}(a)\); if \(z \ge s + n\), then \(h_{Z_X}(s) - n = h_{Z_Y}(s) - \Delta \le h_{Z_Y}(a) - \Delta = h_{Z_X}(a) - n\). In both cases \(s \in L(X)\).

\textbf{(Strict monotonicity of \(\Lambda\), (3)).} For a \(\mathrm{HEAD}\) edge \(H_1 \to H_2\), part (2) gives \(m(H_2) \ge m(H_1)\). If \(m(H_2) = m(H_1) =: m\), then \(\max(H_1) \ge m + n\) by the Window Property, so \(H_1 \to H_2\) deletes \(\max(H_1) \notin [m, m + n - 1]\) and inserts \(v \in [\max(H_1) - n, \max(H_1)) \setminus H_1\): if \(v < m + n\) then \(R_m(H_2) >_{\mathrm{lex}} R_m(H_1)\), while if \(v \ge m + n\) then \(R_m(H_2) = R_m(H_1)\) and \(-\max(H_2) > -\max(H_1)\). For a path \(H_1 \to T_0 \to \dots \to T_r \to H_2\) with \(T_0, \dots, T_r\) \(\mathrm{TAIL}\), set \(u_j := \min(T_j)\); by \emph{(iii)}, \(u_0 = \min(H_1) < u_1 < \dots < u_r < \min(H_2)\). Part (2) yields \(L(H_2) \cap [0, u_0 - 1] \subseteq L(H_1)\), so \(m(H_2) \ge m(H_1)\). If \(m(H_2) = m(H_1) =: m\), then the only elements of \([m, m + n - 1]\) deleted along the path are \(u_0, \dots, u_r\) (as \(\max(H_1) \ge m + n\)), whereas by \emph{(ii)} the element \(z_r\) inserted at \(T_r \to H_2\) satisfies \(u_0 < \dots < u_r < z_r < a^*(Z_{T_r}) < n \le m + n\). Thus \(z_r \in H_2 \setminus H_1\) and \(H_1 \cap (z_r, m + n - 1] \subseteq H_2 \cap (z_r, m + n - 1]\), forcing \(R_m(H_2) >_{\mathrm{lex}} R_m(H_1)\).

\textbf{(Acyclicity and fullness, (4)).} No directed cycle in \(\mathcal{I}_{k,n}\) can consist solely of \(\mathrm{TAIL}\) vertices (as \(\min(X)\) strictly increases), nor contain a \(\mathrm{HEAD}\) vertex (as \(\Lambda\) strictly increases around the cycle by (3)). Hence \(G|_{\mathcal{I}_{k,n}}\) is a finite DAG whose sinks are \(\mathrm{BASE}\) vertices, all of which lie in \(\mathcal{A}_{k,n}\). Reverse topological induction using Proposition~2.1 shows \(\mathcal{E}(X) \in \mathcal{A}_{k,n}\) for every \(X \in \mathcal{I}_{k,n} \supset \operatorname{Kap}_{k,n}\). Since Kapranov's collection generates \(D^b(\mathrm{Gr}(k, n))\), we conclude \(\mathcal{A}_{k,n} = D^b(\mathrm{Gr}(k, n))\) and \(\mathcal{C}_{k,n} = 0\).
\end{proof}

\section{\texorpdfstring{The Categorical Reduction: Complete Hom-Vanishing and Boundary Chopping}{The Categorical Reduction: Complete Hom-Vanishing and Boundary Chopping}}

We now prove Theorem~1.2(1) in full generality for arbitrary \(1 \le k < n\). Throughout this section we follow the conventions of \cite{KS20}: in a semiorthogonal decomposition \(\mathcal{T} = \langle \mathcal{B}_1, \mathcal{B}_2 \rangle\), one has \(\operatorname{Ext}^\bullet(\mathcal{B}_2, \mathcal{B}_1) = 0\), so \(\mathcal{B}_1 = \mathcal{B}_2^\perp\) and \(\mathcal{B}_2 = {}^\perp \mathcal{B}_1\).

We record the exact \(\operatorname{Ext}\)-vanishing and degree-concentration properties needed below. At equal twists, Kapranov's theorem \cite{Kap88} gives \(\operatorname{Ext}^\bullet(\Sigma^\lambda \mathcal{U}^*, \Sigma^\mu \mathcal{U}^*) = 0\) whenever \(\lambda \not\subseteq \mu\); and by Serre duality (\(\omega_{\mathrm{Gr}(k,n)} \cong \mathcal{O}(-n)\), \(\dim \mathrm{Gr}(k, n) = k(n - k)\)),
\[
\operatorname{Ext}^r(E, F)^* \cong \operatorname{Ext}^{k(n - k) - r}\bigl(F,\; E(-n)\bigr) \qquad \forall E, F \in D^b(\mathrm{Gr}(k, n)).
\]
For distinct twists \(0 < t < n\), \cite[{Theorem~4.3}]{Fon13} proves vanishing for \(0 < t < o(\lambda)\) and \cite[{Lemma~4.6}]{KS20} for \(0 < t \le n/e\); in Proposition~3.2(2) we need the full range \(0 < t < n\) as well as single-degree concentration at \(t = o(\mu)\). We now prove both; only the dimension in Lemma~3.0(2) is quoted from the literature.

\begin{stmt}{Lemma~3.0}[{Full-Range \(\operatorname{Ext}\)-Vanishing and Single-Degree Concentration}]
\emph{Let \(\lambda, \mu \in Y^{mu}_{k,n}\) and let \(0 < t < n\). If \(\operatorname{Ext}^r(\Sigma^\lambda \mathcal{U}^*(t),\, \Sigma^\mu \mathcal{U}^*) \neq 0\), then}
\[
\lambda = \mu, \qquad o(\lambda) \mid t, \qquad \text{and} \qquad r = \frac{kt(n - k)}{n}.
\]
\emph{In particular:}

\begin{enumerate}
\tightlist
\item
  \emph{For all integers \(r_1, r_2\) with \(0 < r_1 - r_2 < n\) and all \(\lambda \neq \mu\) in \(Y^{mu}_{k,n}\),}
  \[
  \operatorname{Ext}^\bullet\bigl(\mathfrak{a}(r_1),\, \mathcal{A}_0(r_2)\bigr) = 0, \qquad \operatorname{Ext}^\bullet\bigl(\mathcal{A}_0(r_1),\, \mathfrak{a}(r_2)\bigr) = 0, \qquad \operatorname{Ext}^\bullet\bigl(\Sigma^\lambda \mathcal{U}^*(r_1),\, \Sigma^\mu \mathcal{U}^*(r_2)\bigr) = 0.
  \]
\item
  \emph{For every short diagram \(\mu \in Y^{mu}_{k,n}\) of period \(p = o(\mu) = n/d\), \(\operatorname{RHom}(\Sigma^\mu \mathcal{U}^*(p),\, \Sigma^\mu \mathcal{U}^*) \simeq \mathbf{k}[-k(n - k)/d]\) is \(1\)-dimensional and concentrated in the single degree \(k(n - k)/d\).}
\end{enumerate}
\end{stmt}

\begin{proof}
Set \(w := n - k\). By the Littlewood--Richardson decomposition of \(\Sigma^\lambda \mathcal{U} \otimes \Sigma^\mu \mathcal{U}^*\), let \(\beta = (\beta_1 \ge \dots \ge \beta_k)\) be the highest weight of an irreducible constituent \(\Sigma^\beta \mathcal{U}^*\) with \(H^r(\mathrm{Gr}(k, n),\, \Sigma^\beta \mathcal{U}^*(-t)) \neq 0\), and put \(\alpha := \beta - (t, \dots, t)\). Since \(\Sigma^\lambda \mathcal{U} \cong \Sigma^{(-\lambda_k, \dots, -\lambda_1)} \mathcal{U}^*\), Weyl's tensor-product inequalities (\(\gamma_{a + b - 1} \le \xi_a + \eta_b\) for any constituent \(\gamma\) of \(\Sigma^\xi \otimes \Sigma^\eta\), see \cite{Ful00}; they hold for all dominant integral weights, since one may twist by powers of the determinant), applied also to the dual tensor product, give
\[
\beta_{a + b - 1} \le \mu_a - \lambda_{k + 1 - b}, \qquad \beta_{k + 2 - a - b} \ge \mu_{k + 1 - a} - \lambda_b \qquad (a, b \ge 1,\; a + b - 1 \le k), \tag{3.0}
\]
and in particular \(-\lambda_{k + 1 - i} - t \le \alpha_i \le \mu_i - t\) for \(1 \le i \le k\) (cf. \cite[{Lemma~2.10}]{Fon13}).

By the Borel--Weil--Bott theorem on \(\mathrm{Gr}(k, n)\) (\cite[{Section~2.2}]{Fon13}), the sequence \((\alpha_1 + n - 1, \dots, \alpha_k + w, w - 1, \dots, 0)\) is nonsingular. Because \(\alpha_1 + n - 1 \ge -\lambda_k - t + n - 1 = n - 1 - t \ge 0\) and \(\alpha_k + w \le \mu_k - t + w = w - t < w\), the strictly decreasing entries \(\alpha_1 + n - 1 > \dots > \alpha_k + w\) cannot all lie below \(0\) nor all at or above \(w\); since none may lie in \([0, w - 1]\), we have \(k \ge 2\) and there is a unique cut \(1 \le j \le k - 1\) such that \(\alpha_j + n - j \ge w\) and \(\alpha_{j + 1} + n - j - 1 \le -1\), i.e., setting \(\ell := k - j \ge 1\),
\[
\alpha_j \ge -\ell, \qquad \alpha_{j + 1} \le -\ell - w.
\]
By upper-triangularity (\(\mu_j \le \ell w / k\) and \(\lambda_\ell \le j w / k\)), we obtain
\[
-\ell \le \alpha_j \le \frac{\ell w}{k} - t, \qquad -\frac{jw}{k} - t \le \alpha_{j + 1} \le -\ell - w,
\]
where the first chain gives \(t \le \ell + \ell w / k = \ell n / k\) and the second gives \(t \ge \ell + w - jw / k = \ell n / k\). Hence \(t = \ell n / k\). In particular, \(h := \ell w / k = t - \ell\) and \(f := jw / k = w - h\) are positive integers, and the cut inequalities become \(\beta_j \ge h\) and \(\beta_{j + 1} \le -f\).

Applying the first inequality of (3.0) with \((a, b) = (i, j + 1 - i)\) (\(1 \le i \le j\)) gives \(\mu_i - \lambda_{\ell + i} \ge \beta_j \ge h\), and applying the second inequality with \((a, b) = (\ell + 1 - i, i)\) (\(1 \le i \le \ell\)) gives \(\lambda_i - \mu_{j + i} \ge -\beta_{j + 1} \ge f\). For \(i = j\) and \(i = \ell\), respectively, these inequalities and upper-triangularity force \(\mu_j = h\), \(\lambda_k = 0\) and \(\lambda_\ell = f\), \(\mu_k = 0\). Hence the diagrams split at their diagonal contacts as
\[
\lambda = (f + A,\, B), \qquad \mu = (h + C,\, D),
\]
where \(A, D \in Y_{\ell, \ell + h}\) satisfy \(A \supseteq D\) and \(B, C \in Y_{j, j + f}\) satisfy \(C \supseteq B\). Let \(a, d \in \{0, 1\}^t\) (length \(\ell + h = t\)) and \(b, c \in \{0, 1\}^{n - t}\) (length \(j + f = n - t\)) be the reversed indicator words of \(X_A, X_D \subset [0, t - 1]\) and \(X_B, X_C \subset [0, n - t - 1]\), respectively. Then the reversed indicator word of \(X_\lambda\) is \(ab\), and \(n - t = j + f \in M(Z_\lambda)\) has reversed indicator word \(ba\); since \(\lambda \in Y^{mu}_{k,n}\) is lex-minimal, \(ab \le_{\mathrm{lex}} ba\). Similarly, \(cd \le_{\mathrm{lex}} dc\), while \(B \subseteq C\) and \(D \subseteq A\) imply \(b \le_{\mathrm{lex}} c\) and \(d \le_{\mathrm{lex}} a\).

For any nonempty binary words \(x, y\), if \(xy \le_{\mathrm{lex}} yx\), then induction on \(m, r' \ge 1\) yields \(x^m y^{r'} \le_{\mathrm{lex}} y^{r'} x^m\) (for \(r' = 1\) the step is \(x^{m + 1} y \le_{\mathrm{lex}} x y x^m \le_{\mathrm{lex}} y x^{m + 1}\), and the step in \(r'\) is similar); taking \(m = |y|\) and \(r' = |x|\) compares equal-length prefixes to give \(x^{|y|} \le_{\mathrm{lex}} y^{|x|}\) and hence \(x^\infty \le_{\mathrm{lex}} y^\infty\). Chaining our four inequalities yields
\[
a^\infty \le_{\mathrm{lex}} b^\infty \le_{\mathrm{lex}} c^\infty \le_{\mathrm{lex}} d^\infty \le_{\mathrm{lex}} a^\infty,
\]
forcing \(a^\infty = b^\infty = c^\infty = d^\infty\). Equal lengths imply \(a = d\) (\(A = D\)) and \(b = c\) (\(B = C\)), and \(a^\infty = b^\infty\) implies \(ab = ba = cd\), because \(ab\) and \(ba\) are both the prefix of length \(n\) of this infinite word; hence \(\lambda = \mu\) and its reversed indicator word is invariant under cyclic shift by \(t\), so \(o(\lambda) \mid t\). Finally, in the nonsingular Borel--Weil--Bott sequence, the first \(j\) entries are \(\ge w\), the next \(\ell\) entries are \(\le -1\), and the last \(w\) entries are \(w - 1, \dots, 0\); thus the inversion number is uniquely \(r = \ell w = kt(n - k)/n\). For \(t = p = n/d\), \cite[{Section~4.1}]{KS20} (from \cite[{Lemma~5.1}]{Fon13}) gives \(\dim \operatorname{Ext}^{k(n - k)/d}(\Sigma^\mu \mathcal{U}^*(p), \Sigma^\mu \mathcal{U}^*) = 1\), establishing (2), and (1) is immediate.
\end{proof}

\subsection{\texorpdfstring{Residual Objects Associated to Resolved Short Diagrams}{Residual Objects Associated to Resolved Short Diagrams}}

Let \(\mathcal{S} \subset Y^{mu}_{k,n}\) be any subset of short diagrams such that Conjecture~4.1 (\(C_\nu \in \mathcal{K}_\nu\)) holds for every \(\nu \in \mathcal{S}\). Following \cite[{Section~4.1}]{KS20}, for each \(\nu \in \mathcal{S}\) with \(q := o(\nu) = n/e < n\) (\(e > 1\)) and each \(0 \le j < q\), the semiorthogonal decomposition
\[
\mathcal{K}_\nu = \Bigl\langle \bigl\langle \mathfrak{a}_\nu^+(-q),\; \mathfrak{a}(1 - q),\; \dots,\; \mathfrak{a}(-1 - j) \bigr\rangle,\; \bigl\langle \mathfrak{a}(-j),\; \dots,\; \mathfrak{a}(-1),\; \mathfrak{a}_\nu^- \bigr\rangle \Bigr\rangle
\]
(where blocks with an empty range of twists are omitted) produces a distinguished triangle \(C_\nu^{\ge -j} \to C_\nu \to C_\nu^{<-j}\) with
\[
C_\nu^{\ge -j}(j) \in \bigl\langle \mathfrak{a},\; \mathfrak{a}(1),\; \dots,\; \mathfrak{a}(j - 1),\; \mathfrak{a}_\nu^-(j) \bigr\rangle \subset \mathfrak{R}, \qquad C_\nu^{<-j}(j) \in \bigl\langle \mathfrak{a}_\nu^+(j - q),\; \mathfrak{a}(j - q + 1),\; \dots,\; \mathfrak{a}(-1) \bigr\rangle.
\]
Define \(F_\nu^j \in D^b(\mathrm{Gr}(k, n))\) as the cone of the composition \(C_\nu^{\ge -j}(j) \to C_\nu(j) \to \Sigma^\nu \mathcal{U}^*(j)\):
\[
C_\nu^{\ge -j}(j) \longrightarrow \Sigma^\nu \mathcal{U}^*(j) \longrightarrow F_\nu^j. \tag{3.1}
\]
Applying the octahedral axiom to (3.1), \(C_\nu^{\ge -j}(j) \to C_\nu(j) \to C_\nu^{<-j}(j)\), and the defining triangle \(C_\nu(j) \to \Sigma^\nu \mathcal{U}^*(j) \to \Sigma^\nu \mathcal{U}^*(j - q)[k(n - k)/e]\) yields the second distinguished triangle
\[
\Sigma^\nu \mathcal{U}^*(j - q)\bigl[k(n - k)/e - 1\bigr] \longrightarrow C_\nu^{<-j}(j) \longrightarrow F_\nu^j. \tag{3.2}
\]
(Note that the shift in \cite[{(4.9)}]{KS20} is written \(k(n - d)/d - 1\) by a misprint; the exact shift from \cite[{(4.1)}]{KS20} is \(k(n - k)/e - 1\), though only the existence of the triangle is used below.)

\begin{stmt}{Proposition~3.1}[{Admissibility and Orthogonality of \(\mathcal{F}_{\mathcal{S}}\)}]
\emph{Define \(\mathcal{F}_{\mathcal{S}} := \langle F_\nu^j \mid \nu \in \mathcal{S},\, 0 \le j < o(\nu) \rangle \subset D^b(\mathrm{Gr}(k, n))\). Then:}

\begin{enumerate}
\tightlist
\item
  \emph{Every \(F_\nu^j\) belongs to \(\mathcal{R}_{k,n} = \mathfrak{R}^\perp\), so \(\operatorname{Ext}^\bullet(\mathfrak{R}, \mathcal{F}_{\mathcal{S}}) = 0\).}
\item
  \emph{The objects \(\{F_\nu^j \mid \nu \in \mathcal{S},\, 0 \le j < o(\nu)\}\) form a finite completely orthogonal exceptional collection; in particular, \(\mathcal{F}_{\mathcal{S}}\) is an admissible subcategory of \(D^b(\mathrm{Gr}(k, n))\).}
\item
  \emph{For every \(\nu \in \mathcal{S}\) and \(0 \le j < o(\nu)\), we have \(\Sigma^\nu \mathcal{U}^*(j) \in \langle \mathcal{F}_{\mathcal{S}}, \mathfrak{R} \rangle\).}
\end{enumerate}
\end{stmt}

\begin{proof}
\textbf{(1)} Fix \(\nu \in \mathcal{S}\) (\(q = o(\nu) = n/e\)) and \(0 \le j < q\). For \(0 \le s \le j\), we have \(0 < s - (j - q) \le q < n\) and \(0 < s - r \le q < n\) for all \(j - q \le r \le -1\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), \Sigma^\nu \mathcal{U}^*(j - q)) = 0\) and \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), C_\nu^{<-j}(j)) = 0\); by (3.2), \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), F_\nu^j) = 0\). For \(j < s \le n - 1\), we have \(0 < s - r < n\) for all \(0 \le r \le j\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), C_\nu^{\ge -j}(j)) = 0\) and \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), \Sigma^\nu \mathcal{U}^*(j)) = 0\); by (3.1), \(\operatorname{Ext}^\bullet(\mathfrak{a}(s), F_\nu^j) = 0\). Thus \(F_\nu^j \in \mathfrak{R}^\perp\).

\textbf{(2)} By (3.1) and (1), \(F_\nu^j \cong L_{\langle \mathfrak{a}, \dots, \mathfrak{a}(j-1), \mathfrak{a}_\nu^-(j) \rangle}(\Sigma^\nu \mathcal{U}^*(j))\) is the left mutation of the exceptional object \(\Sigma^\nu \mathcal{U}^*(j) \in {}^\perp \langle \mathfrak{a}, \dots, \mathfrak{a}(j-1), \mathfrak{a}_\nu^-(j) \rangle\), hence is exceptional (\cite{BK89}, \cite[{Section~4.1}]{KS20}). For any two pairs \((\nu_1, j_1) \neq (\nu_2, j_2)\) with \(\nu_1, \nu_2 \in \mathcal{S}\):

\begin{itemize}
\tightlist
\item
  If \(j_1 > j_2\), apply \(\operatorname{Ext}^\bullet(-, F_{\nu_2}^{j_2})\) to (3.1) for \(F_{\nu_1}^{j_1}\): we have \(\operatorname{Ext}^\bullet(C_{\nu_1}^{\ge -j_1}(j_1), F_{\nu_2}^{j_2}) = 0\) by (1), while by (3.1) for \(F_{\nu_2}^{j_2}\), \(\operatorname{Ext}^\bullet(\Sigma^{\nu_1} \mathcal{U}^*(j_1), C_{\nu_2}^{\ge -j_2}(j_2)) = 0\) (as \(0 < j_1 - r < n\) for \(0 \le r \le j_2\)) and \(\operatorname{Ext}^\bullet(\Sigma^{\nu_1} \mathcal{U}^*(j_1), \Sigma^{\nu_2} \mathcal{U}^*(j_2)) = 0\) (as \(0 < j_1 - j_2 < n\), and if \(\nu_1 = \nu_2\) then \(j_1 - j_2 < o(\nu_1)\)). Hence \(\operatorname{Ext}^\bullet(F_{\nu_1}^{j_1}, F_{\nu_2}^{j_2}) = 0\).
\item
  If \(j_1 \le j_2\), the four vanishing lemmas \cite[{Lemmas~4.3--4.6}]{KS20} use only triangles (3.1) for \(F_{\nu_1}^{j_1}\) and (3.2) for \(F_{\nu_2}^{j_2}\), yielding \(\operatorname{Ext}^\bullet(F_{\nu_1}^{j_1}, F_{\nu_2}^{j_2}) = 0\).
\end{itemize}

Thus \(\{F_\nu^j\}\) is a finite completely orthogonal exceptional collection, so \(\mathcal{F}_{\mathcal{S}}\) is admissible \cite{BK89}. \textbf{(3)} follows immediately from (3.1) since \(C_\nu^{\ge -j}(j) \in \mathfrak{R}\).
\end{proof}

\subsection{\texorpdfstring{Complete Hom-Vanishing and Boundary Chopping}{Complete Hom-Vanishing and Boundary Chopping}}

\begin{stmt}{Proposition~3.2}[{Complete Hom-Vanishing}]
\emph{Let \(\mu \in Y^{mu}_{k,n}\) be a short diagram with \(p := o(\mu) = n/d < n\) (\(d > 1\)), and let \(\nu \in Y^{mu}_{k,n} \setminus \{\mu\}\) be a short diagram with \(q := o(\nu) = n/e < n\) (\(e > 1\)) satisfying Conjecture~4.1. Then for every \(0 \le j < q\):}

\begin{enumerate}
\tightlist
\item
  \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*,\; F_\nu^j) = 0\) \emph{unconditionally.}
\item
  \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*(p),\; F_\nu^j) = 0\) \emph{whenever at least one of the following holds: (i) \(j \ge 1\), (ii) \(p + q < n\) (equivalently \((d, e) \neq (2, 2)\)), or (iii) \(\nu \not\subseteq \mu\).}
\end{enumerate}
\end{stmt}

\begin{proof}
Apply \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*(i), -)\) (\(i \in \{0, p\}\)) to triangle (3.2) for \(F_\nu^j\). It suffices to prove the vanishing of the two spaces
\[
\text{(I)} := \operatorname{Ext}^\bullet\bigl(\Sigma^\mu \mathcal{U}^*(i),\; \Sigma^\nu \mathcal{U}^*(j - q)\bigr), \qquad \text{(II)} := \operatorname{Ext}^\bullet\bigl(\Sigma^\mu \mathcal{U}^*(i),\; C_\nu^{<-j}(j)\bigr).
\]
For (I), let \(t := i + q - j\). Since \(0 \le j \le q - 1\), we have \(1 \le i + 1 \le t \le i + q\).

\begin{itemize}
\tightlist
\item
  If \(i = 0\), then \(1 \le t \le q < n\), so (I) \(= 0\) since \(\mu \neq \nu\).
\item
  If \(i = p\) and either \(j \ge 1\) or \(p + q < n\), then since \(p \le n/2\) and \(q \le n/2\), we have \(t = p + q - j \le n - 1 < n\), so again \(0 < t < n\) and (I) \(= 0\).
\item
  If \(i = p\), \(j = 0\), and \(p + q = n\) (i.e. \(p = q = n/2\)), then \(t = n\), so Serre duality gives
  \[
  \text{(I)} = \operatorname{Ext}^\bullet\bigl(\Sigma^\mu \mathcal{U}^*(n),\; \Sigma^\nu \mathcal{U}^*\bigr) \cong \operatorname{Ext}^{k(n - k) - \bullet}\bigl(\Sigma^\nu \mathcal{U}^*,\; \Sigma^\mu \mathcal{U}^*\bigr)^* = 0
  \]
  whenever \(\nu \not\subseteq \mu\).
\end{itemize}

For (II), Serre duality gives \(\text{(II)} \cong \operatorname{Ext}^{k(n - k) - \bullet}(C_\nu^{<-j}(j),\, \Sigma^\mu \mathcal{U}^*(i - n))^*\), where \(C_\nu^{<-j}(j) \in \langle \mathfrak{a}_\nu^+(j - q), \mathfrak{a}(j - q + 1), \dots, \mathfrak{a}(-1) \rangle\). For any twist \(r \in [j - q, -1]\) we have \(r - (i - n) \le n - 1 - i \le n - 1 < n\), and \(r - (i - n) \ge n - i - q + j\).

\begin{itemize}
\tightlist
\item
  If \(i = 0\), then \(r - (i - n) \ge n - q > 0\) for all \(r \in [j - q, -1]\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}(r), \Sigma^\mu \mathcal{U}^*(-n)) = 0\) and (II) \(= 0\).
\item
  If \(i = p\) and either \(j \ge 1\) or \(p + q < n\), then \(r - (p - n) \ge n - p - q + j > 0\) for all \(r \in [j - q, -1]\), so again \(\operatorname{Ext}^\bullet(\mathfrak{a}(r), \Sigma^\mu \mathcal{U}^*(p - n)) = 0\) and (II) \(= 0\).
\item
  If \(i = p\), \(j = 0\), and \(p = q = n/2\), then for every \(r \in [1 - n/2, -1]\) we have \(0 < r - (-n/2) < n\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}(r), \Sigma^\mu \mathcal{U}^*(-n/2)) = 0\); at the remaining term \(r = -n/2\), we need \(\operatorname{Ext}^\bullet(\mathfrak{a}_\nu^+(-n/2), \Sigma^\mu \mathcal{U}^*(-n/2)) = \operatorname{Ext}^\bullet(\mathfrak{a}_\nu^+, \Sigma^\mu \mathcal{U}^*)\). For every \(\lambda \in Y^{mu}_{k,n}\) with \(\lambda \supsetneq \nu\), the hypothesis \(\nu \not\subseteq \mu\) implies \(\lambda \not\subseteq \mu\), whence \(\operatorname{Ext}^\bullet(\Sigma^\lambda \mathcal{U}^*, \Sigma^\mu \mathcal{U}^*) = 0\). Thus (II) \(= 0\) in all cases. \qedhere
\end{itemize}
\end{proof}

\begin{stmt}{Proposition~3.3}[{Elimination and Boundary Chopping --- Proof of Theorem~1.2(1)}]
\emph{Under the hypotheses of Theorem~1.2(1), we have \(C_\mu \in \mathcal{K}_\mu\).}
\end{stmt}

\begin{proof}
Let \(\mathcal{F} := \langle F_\nu^j \mid (\nu, j) \in P \rangle \subseteq \mathcal{F}_{\mathcal{S}}\) be the admissible subcategory generated by the finite completely orthogonal exceptional subcollection \(\{F_\nu^j \mid (\nu, j) \in P\}\). By triangle (3.1), each \(\Sigma^\nu \mathcal{U}^*(j)\) with \((\nu, j) \in P\) lies in \(\langle F_\nu^j, \mathfrak{R} \rangle \subseteq \langle \mathcal{F}, \mathfrak{R} \rangle\), so
\[
\Sigma^\mu \mathcal{U}^*(p) \in \bigl\langle \mathcal{F},\; \Sigma^\mu \mathcal{U}^*,\; \mathfrak{R} \bigr\rangle.
\]
Let \(\mathcal{M} \subset D^b(\mathrm{Gr}(k, n))\) be the smallest triangulated subcategory containing \(\Sigma^\mu \mathcal{U}^*\) and \(\mathfrak{R}\) (which is admissible, as it is generated by a finite exceptional collection, exhibited in the semiorthogonal decomposition of \(\mathcal{M}\) below). By Proposition~3.1(1) and Proposition~3.2(1), we have \(\operatorname{Ext}^\bullet(\mathfrak{R}, \mathcal{F}) = 0\) and \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*, \mathcal{F}) = 0\), so \(\operatorname{Ext}^\bullet(\mathcal{M}, \mathcal{F}) = 0\). Thus \(\langle \mathcal{F}, \mathcal{M} \rangle\) is a semiorthogonal decomposition, yielding a distinguished triangle
\[
E_{\mathrm{R}} \longrightarrow \Sigma^\mu \mathcal{U}^*(p) \longrightarrow E_{\mathrm{L}}, \qquad E_{\mathrm{R}} \in \mathcal{M},\quad E_{\mathrm{L}} \in \mathcal{F}.
\]
By Proposition~3.2(2), \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*(p), E_{\mathrm{L}}) = 0\), so the map \(\Sigma^\mu \mathcal{U}^*(p) \to E_{\mathrm{L}}\) vanishes. Hence \(E_{\mathrm{L}}\) is a direct summand of \(E_{\mathrm{R}}[1] \in \mathcal{M}\); since \(\operatorname{Ext}^\bullet(\mathcal{M}, \mathcal{F}) = 0\), this forces \(E_{\mathrm{L}} = 0\) and
\[
\Sigma^\mu \mathcal{U}^*(p) \in \mathcal{M}. \tag{3.3}
\]

We now chop the extraneous blocks from both ends of \(\mathcal{M}\). Decompose \(\mathfrak{a}\) at twist \(0\) and at twist \(p\) as
\[
\mathfrak{a} = \langle \mathfrak{a}_{\not\supset \mu},\; \mathfrak{a}_\mu^+ \rangle, \qquad \mathfrak{a} = \langle \mathfrak{a}_\mu^-,\; \mathfrak{a}_{\not\subset \mu} \rangle,
\]
where \(\mathfrak{a}_{\not\supset \mu} := \langle \Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y^{mu}_{k,n},\, o(\lambda) = n,\, \lambda \nsupseteq \mu \rangle\) and \(\mathfrak{a}_{\not\subset \mu} := \langle \Sigma^\lambda \mathcal{U}^* \mid \lambda \in Y^{mu}_{k,n},\, o(\lambda) = n,\, \lambda \nsubseteq \mu \rangle\) (noting \(\lambda \neq \mu\) automatically since \(o(\lambda) = n > o(\mu)\)). Both decompositions are semiorthogonal: if \(\lambda_1 \supsetneq \mu\) and \(\lambda_2 \nsupseteq \mu\) then \(\lambda_1 \nsubseteq \lambda_2\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}_\mu^+, \mathfrak{a}_{\not\supset \mu}) = 0\); similarly, if \(\lambda_1 \nsubseteq \mu\) and \(\lambda_2 \subsetneq \mu\) then \(\lambda_1 \nsubseteq \lambda_2\), so \(\operatorname{Ext}^\bullet(\mathfrak{a}_{\not\subset \mu}, \mathfrak{a}_\mu^-) = 0\).

Furthermore, \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*, \mathfrak{a}_{\not\supset \mu}) = 0\) (as \(\mu \nsubseteq \lambda\) for \(\lambda \in \mathfrak{a}_{\not\supset \mu}\)), \(\operatorname{Ext}^\bullet(\mathfrak{a}_\mu^+, \Sigma^\mu \mathcal{U}^*) = 0\) (as \(\lambda \nsubseteq \mu\) for \(\lambda \in \mathfrak{a}_\mu^+\)), and \(\operatorname{Ext}^\bullet(\mathfrak{a}(r), \Sigma^\mu \mathcal{U}^*) = 0\) for \(1 \le r \le n - 1\) by Lemma~3.0(1). Therefore \(\mathcal{M}\) admits the semiorthogonal decomposition
\[
\mathcal{M} = \Bigl\langle \mathfrak{a}_{\not\supset \mu},\; \Sigma^\mu \mathcal{U}^*,\; \mathfrak{a}_\mu^+,\; \mathfrak{a}(1),\; \dots,\; \mathfrak{a}(p - 1),\; \mathfrak{a}_\mu^-(p),\; \mathfrak{a}_{\not\subset \mu}(p),\; \mathfrak{a}(p + 1),\; \dots,\; \mathfrak{a}(n - 1) \Bigr\rangle.
\]
Check the two outer pieces against \(\Sigma^\mu \mathcal{U}^*(p)\):

\begin{itemize}
\tightlist
\item
  \textbf{Left chop:} By Serre duality, \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*(p), \mathfrak{a}_{\not\supset \mu}) \cong \operatorname{Ext}^{k(n - k) - \bullet}(\mathfrak{a}_{\not\supset \mu}(n - p), \Sigma^\mu \mathcal{U}^*)^* = 0\) since \(0 < n - p < n\) (Lemma~3.0(1)). Thus \(\Sigma^\mu \mathcal{U}^*(p)\) has zero component in \(\mathfrak{a}_{\not\supset \mu}\).
\item
  \textbf{Right chop:} Let \(\mathcal{D}_{\mathrm{R}} := \langle \mathfrak{a}_{\not\subset \mu}(p), \mathfrak{a}(p + 1), \dots, \mathfrak{a}(n - 1) \rangle\). For \(\lambda \in \mathfrak{a}_{\not\subset \mu}\), we have \(\lambda \nsubseteq \mu\), so \(\operatorname{Ext}^\bullet(\Sigma^\lambda \mathcal{U}^*(p), \Sigma^\mu \mathcal{U}^*(p)) = 0\); and for \(p < r \le n - 1\), \(0 < r - p < n\) gives \(\operatorname{Ext}^\bullet(\mathfrak{a}(r), \Sigma^\mu \mathcal{U}^*(p)) = 0\). Hence \(\operatorname{Ext}^\bullet(\mathcal{D}_{\mathrm{R}}, \Sigma^\mu \mathcal{U}^*(p)) = 0\), so \(\Sigma^\mu \mathcal{U}^*(p)\) has zero component in \(\mathcal{D}_{\mathrm{R}}\).
\end{itemize}

Therefore (3.3) tightens to
\[
\Sigma^\mu \mathcal{U}^*(p) \in \bigl\langle \Sigma^\mu \mathcal{U}^*,\; \mathcal{K}_\mu(p) \bigr\rangle,
\]
which is a semiorthogonal decomposition with \(\operatorname{Ext}^\bullet(\mathcal{K}_\mu(p), \Sigma^\mu \mathcal{U}^*) = 0\). Consequently, \(\Sigma^\mu \mathcal{U}^*(p)\) fits into a distinguished triangle
\[
K \longrightarrow \Sigma^\mu \mathcal{U}^*(p) \xrightarrow{\;\varphi\;} W, \qquad K \in \mathcal{K}_\mu(p),\quad W \in \langle \Sigma^\mu \mathcal{U}^* \rangle.
\]
Applying \(\operatorname{Ext}^\bullet(-, \Sigma^\mu \mathcal{U}^*)\) and using \(\operatorname{Ext}^\bullet(K, \Sigma^\mu \mathcal{U}^*) = 0\) yields an isomorphism of graded vector spaces
\[
\operatorname{Ext}^\bullet\bigl(W,\; \Sigma^\mu \mathcal{U}^*\bigr) \xrightarrow{\;\sim\;} \operatorname{Ext}^\bullet\bigl(\Sigma^\mu \mathcal{U}^*(p),\; \Sigma^\mu \mathcal{U}^*\bigr),
\]
which by Lemma~3.0(2) is \(1\)-dimensional and concentrated in the single degree \(k(n - k)/d\). Because \(\Sigma^\mu \mathcal{U}^*\) is exceptional, \(\langle \Sigma^\mu \mathcal{U}^* \rangle \simeq D^b(\mathbf{k})\) consists of finite direct sums of shifts of \(\Sigma^\mu \mathcal{U}^*\), and \(\operatorname{Ext}^r(\Sigma^\mu \mathcal{U}^*[s], \Sigma^\mu \mathcal{U}^*)\) is nonzero only for \(r = s\). Thus \(W \cong \Sigma^\mu \mathcal{U}^*[k(n - k)/d]\), and the map \(\varphi : \Sigma^\mu \mathcal{U}^*(p) \to W\) corresponds to the image of \(\mathrm{id}_W\) under the isomorphism \(\operatorname{Hom}(W, W) \xrightarrow{\sim} \operatorname{Hom}(\Sigma^\mu \mathcal{U}^*(p), W)\), hence is a nonzero (and therefore unique up to \(\mathbf{k}^\times\)) morphism in \(\operatorname{Ext}^{k(n - k)/d}(\Sigma^\mu \mathcal{U}^*(p), \Sigma^\mu \mathcal{U}^*) \cong \mathbf{k}\). Comparing with the defining triangle of \(C_\mu\) twisted by \(\mathcal{O}(p)\) gives \(C_\mu(p) \cong K \in \mathcal{K}_\mu(p)\), and twisting by \(\mathcal{O}(-p)\) yields \(C_\mu \in \mathcal{K}_\mu\).
\end{proof}

\section{\texorpdfstring{Suffix-Preservation, Extremal-Block Rigidity, and Period Strict-Increase}{Suffix-Preservation, Extremal-Block Rigidity, and Period Strict-Increase}}

We now prove parts (2) and (3) of Theorem~1.2. Fix a short diagram \(\mu \in Y^{mu}_{k,n}\) with period \(p := o(\mu) = n/d < n\) (\(d \ge 2\)), \(\rho\)-shifted periodic set \(Z_0 := X_\mu + n\mathbb{Z} \in \mathcal{Z}_{k,n}\) (so \(a^*(Z_0) = 0\) and \(M^{\min}(Z_0) = \{0, p, 2p, \dots, n - p\}\)), and starting vertex
\[
H_0 := W(Z_0, p) = Z_0 \cap [p,\, p + n - 1] \in \mathcal{I}_{k,n}.
\]
Note that \(\min(H_0) = p \le n - p\) (since \(d \ge 2\)), \(H_0\) is a \(\mathrm{HEAD}\) vertex (\(a^*(Z_0) = 0 < p\)), \(L(H_0) = M(Z_0) \cap [0, p - 1]\) with \(m(H_0) = 0\), and \(H_0 \cap [p, n - 1] = Z_0 \cap [p, n - 1]\).

\subsection{\texorpdfstring{Suffix-Preservation Invariant (Theorem~1.2(2)(a))}{Suffix-Preservation Invariant (Theorem~1.2(2)(a))}}

\begin{stmt}{Lemma~4.1}[{Suffix-Preservation}]
\emph{Let \(c_{\max} := \max M(Z_0) \in [n - p, n - 1]\), and define}
\[
\mathcal{J}(Z_0) := \Bigl\{ X \in \mathcal{I}_{k,n} \;\Big|\; \min(X) \le c_{\max} \quad \text{and} \quad X \supseteq Z_0 \cap [c_{\max}, n - 1] \Bigr\}.
\]
\emph{Then:}

\begin{enumerate}
\tightlist
\item
  \emph{\(H_0 \in \mathcal{J}(Z_0)\).}
\item
  \emph{For every \(X \in \mathcal{J}(Z_0)\) and every \(r \in (c_{\max}, n - 1]\), we have \(h_{Z_X}(r) > h_{Z_X}(c_{\max})\); hence \(M(Z_X) \cap (c_{\max}, n - 1] = \emptyset\) and \(a^*(Z_X) \le c_{\max}\).}
\item
  \emph{\(\mathcal{J}(Z_0)\) is closed under all edges of the canonical reduction rule, and for every edge \(X \to Y\) in \(\mathcal{J}(Z_0)\) we have \(X \cap [c_{\max}, n - 1] \subseteq Y \cap [c_{\max}, n - 1]\).}
\end{enumerate}
\end{stmt}

\begin{proof}
\textbf{(1)} Since \(p \le n - p \le c_{\max}\) and \(H_0 \cap [p, n - 1] = Z_0 \cap [p, n - 1]\), \(H_0 \in \mathcal{J}(Z_0)\).

\textbf{(2)} Since \(Z_X \cap [c_{\max}, n - 1] \supseteq X \cap [c_{\max}, n - 1] \supseteq Z_0 \cap [c_{\max}, n - 1]\), for every \(r \in [c_{\max}, n]\) we have
\[
h_{Z_X}(r) - h_{Z_X}(c_{\max}) = \bigl(h_{Z_0}(r) - h_{Z_0}(c_{\max})\bigr) + n \cdot \bigl|(Z_X \setminus Z_0) \cap [c_{\max}, r - 1]\bigr|. \tag{4.1}
\]
Because \(c_{\max} = \max M(Z_0)\), we have \(h_{Z_0}(r) > h_{Z_0}(c_{\max})\) strictly for every \(r \in (c_{\max}, n - 1]\), while the second term is non-negative. Thus \(h_{Z_X}(r) > h_{Z_X}(c_{\max}) \ge \min h_{Z_X}\) for all \(r \in (c_{\max}, n - 1]\), giving \(M(Z_X) \cap (c_{\max}, n - 1] = \emptyset\) and \(a^*(Z_X) \le \max M(Z_X) \le c_{\max}\).

\textbf{(3)} Let \(X \in \mathcal{J}(Z_0)\) and let \(X \to Y\) be an edge. If \(X\) is \(\mathrm{HEAD}\), the deleted element is \(\max(X) \ge n > n - 1\), so \(Y \cap [c_{\max}, n - 1] \supseteq X \cap [c_{\max}, n - 1]\) and \(\min(Y) \le \min(X) \le c_{\max}\). If \(X\) is \(\mathrm{TAIL}\), then by (2) we have \(\min(X) < a^*(Z_X) \le c_{\max}\), so the deleted element \(\min(X)\) lies strictly below \(c_{\max}\); hence \(Y \cap [c_{\max}, n - 1] \supseteq X \cap [c_{\max}, n - 1] \supseteq Z_0 \cap [c_{\max}, n - 1]\). Since \(c_{\max} \in M(Z_0) \subseteq Z_0\), we have \(c_{\max} \in Z_0 \cap [c_{\max}, n - 1] \subseteq Y\), and hence \(\min(Y) \le c_{\max}\). Together with Theorem~2.3(1), \(Y \in \mathcal{J}(Z_0)\).
\end{proof}

\subsection{\texorpdfstring{Unique-Minimum Period Strict-Increase (Theorem~1.2(2)(b)(i))}{Unique-Minimum Period Strict-Increase (Theorem~1.2(2)(b)(i))}}

\begin{stmt}{Proposition~4.2}
\emph{Suppose \(c_{\max} = n - p\) (equivalently, \(M(Z_0) = \{0, p, 2p, \dots, n - p\}\)). Then every vertex \(X \in \mathcal{I}_{k,n}\) reachable from \(H_0 = W(Z_0, p)\) satisfies \(\min(X) \le n - p\), \(a^*(Z_X) \le n - p\), and \(X \supseteq Z_0 \cap [n - p, n - 1]\). Moreover, if \(Z_X \neq Z_0\), then \(o(Z_X) > p\) strictly.}
\end{stmt}

\begin{proof}
The first assertions are immediate from Lemma~4.1 since \(c_{\max} = n - p\). Let \(q := o(Z_X)\). By Lemma~2.2(1), \(b^* := a^*(Z_X) + n - q = \max M^{\min}(Z_X)\) belongs to \(M(Z_X)\). By Lemma~4.1(2), \(b^* \le n - p\), so
\[
q = a^*(Z_X) + n - b^* \ge a^*(Z_X) + p \ge p.
\]
If \(q = p\), then \(Z_X\) is \(p\)-periodic, so \(|Z_X \cap [n - p, n - 1]| = kp/n = |Z_0 \cap [n - p, n - 1]|\). Since \(Z_X \cap [n - p, n - 1] \supseteq Z_0 \cap [n - p, n - 1]\), equality holds on \([n - p, n - 1]\), and by \(p\)-periodicity of both sets we obtain \(Z_X = Z_0\). Thus \(Z_X \neq Z_0\) implies \(q > p\).
\end{proof}

\subsection{\texorpdfstring{Extremal-Block Rigidity and Period Strict-Increase (Theorem~1.2(2)(b)(ii))}{Extremal-Block Rigidity and Period Strict-Increase (Theorem~1.2(2)(b)(ii))}}

We now extend Proposition~4.2 to the extremal-block case where \(k \mid n\) or \((n - k) \mid n\).

\begin{stmt}{Proposition~4.3}[{Extremal-Block Rigidity}]
\emph{Assume that either:}

\begin{itemize}
\tightlist
\item
  \emph{(Type I) \(k \mid n\), with \(n_0 := n/k \ge 2\), or}
\item
  \emph{(Type II) \((n - k) \mid n\), with \(n_0 := n/(n - k) \ge 2\),}
\end{itemize}

\emph{and suppose \(M(Z_0) \cap [0, p - 1] = \{0, n_0, 2n_0, \dots, (r - 1)n_0\}\) for some \(r \ge 1\). Define}
\[
\mathcal{J}_p(Z_0) := \Bigl\{ X \in \mathcal{I}_{k,n} \;\Big|\; \min(X) \le n - p \quad \text{and} \quad X \supseteq Z_0 \cap [n - p, n - 1] \Bigr\}.
\]
\emph{Then:}

\begin{enumerate}
\tightlist
\item
  \emph{For every \(X \in \mathcal{J}_p(Z_0)\), we have \(a^*(Z_X) \le n - p\).}
\item
  \emph{\(\mathcal{J}_p(Z_0)\) contains \(H_0\) and is closed under all edges of the canonical reduction rule.}
\item
  \emph{For every \(X \in \mathcal{J}_p(Z_0)\) with \(Z_X \neq Z_0\), we have \(o(Z_X) > p\) strictly.}
\end{enumerate}
\end{stmt}

\begin{proof}
If \(r = 1\) then \(c_{\max} = n - p\) and \(\mathcal{J}_p(Z_0) = \mathcal{J}(Z_0)\), so (1) and (2) are contained in Lemma~4.1, and the proof of Proposition~4.2 gives (3) for every vertex of this set. Assume \(r \ge 2\). Since \(p = o(Z_0) > n_0\) is a multiple of \(n_0\) and \(Z_0\) cannot be \(n_0\)-periodic, we have \(r < p/n_0\), so \(n - n_0 \notin M(Z_0)\). For each \(0 \le j \le r - 2\), \(h_{Z_0}(jn_0) = h_{Z_0}((j+1)n_0) = \min h_{Z_0}\) implies \(|Z_0 \cap [jn_0, (j+1)n_0 - 1]| = k n_0 / n\). Thus:

\begin{itemize}
\tightlist
\item
  Under Type I (\(k n_0 / n = 1\)), since \(jn_0 \in M(Z_0) \subset Z_0\), we have \(Z_0 \cap [jn_0, (j+1)n_0 - 1] = \{jn_0\}\).
\item
  Under Type II (\(k n_0 / n = n_0 - 1\)), since \((j+1)n_0 \in M(Z_0)\) forces \((j+1)n_0 - 1 \notin Z_0\), we have \(Z_0 \cap [jn_0, (j+1)n_0 - 1] = [jn_0, (j+1)n_0 - 2]\).
\end{itemize}

\textbf{(1)} Let \(X \in \mathcal{J}_p(Z_0)\), and suppose for contradiction that \(a := a^*(Z_X) > n - p\). Since \(Z_X \cap [n - p, n - 1] \supseteq Z_0 \cap [n - p, n - 1]\), for every \(s \in [n - p, n]\) we have
\[
h_{Z_X}(s) - h_{Z_X}(n - p) = \bigl(h_{Z_0}(s) - h_{Z_0}(n - p)\bigr) + n \cdot \bigl|(Z_X \setminus Z_0) \cap [n - p, s - 1]\bigr| \ge 0. \tag{4.2}
\]
Evaluating (4.2) at \(s = a \in M(Z_X) \cap (n - p, n - 1]\) forces \(h_{Z_X}(a) = h_{Z_X}(n - p) = \min h_{Z_X}\), hence \(n - p \in M(Z_X)\), \(a \in M(Z_0) \cap (n - p, n - 1]\), and \(Z_X \cap [n - p, a - 1] = Z_0 \cap [n - p, a - 1]\). In particular, \(a = n - p + j n_0\) for some \(1 \le j \le r - 1\) (so \(a\) is a positive multiple of \(n_0\)), \(a - n_0 \in M(Z_X)\), and \(Z_X \cap [a - n_0, a - 1] = Z_0 \cap [a - n_0, a - 1]\).

We claim that for \textbf{every} \(c \in M(Z_X)\) with \(0 \le c < a\), we have \((c - n_0) \bmod n \in M(Z_X)\):

\begin{itemize}
\tightlist
\item
  \textbf{Under Type I (\(k \mid n\)):} Since \(Z_X \cap [a - n_0, a - 1] = \{a - n_0\}\), we have \((W(Z_X, a) - a) \cap [n - n_0, n - 1] = \{n - n_0\}\), so \(\max(W(Z_X, a) - a) = n - n_0\). Because \(c \in M(Z_X)\) and \(c < a = a^*(Z_X)\), we have the strict inequality \(\lambda(Z_X, a) <_{\mathrm{lex}} \lambda(Z_X, c)\), which forces \(y := \max(W(Z_X, c) - c) \ge n - n_0\). Let \(w := c + y - n \in [c - n_0, c - 1]\). Then \(w \in Z_X\) and \(Z_X \cap [w + 1, c - 1] = \emptyset\). Since \(h_{Z_X}\) steps by \(+k(n_0 - 1)\) on \(Z_X\) and \(-k\) on \(\mathbb{Z} \setminus Z_X\),
  \[
  h_{Z_X}(c) - h_{Z_X}(w) = k(n_0 - 1) - k(c - 1 - w) = k\bigl(w - (c - n_0)\bigr) \ge 0.
  \]
  Since \(c \in M(Z_X)\), we have \(h_{Z_X}(c) \le h_{Z_X}(w)\), forcing equality: \(w = c - n_0\) and \(h_{Z_X}(c - n_0) = h_{Z_X}(c) = \min h_{Z_X}\), so \((c - n_0) \bmod n \in M(Z_X)\).
\item
  \textbf{Under Type II (\((n - k) \mid n\)):} Since \(Z_X \cap [a - n_0, a - 1] = [a - n_0, a - 2]\), we have \((W(Z_X, a) - a) \cap [n - n_0, n - 1] = [n - n_0, n - 2]\). For \(c \in M(Z_X)\) with \(c < a\), we have \(c - 1 \notin Z_X\), so \(n - 1 \notin W(Z_X, c) - c\). Since \([n - n_0, n - 2]\) is the lexicographically largest subset of \([n - n_0, n - 1]\) avoiding \(n - 1\), the strict inequality \(\lambda(Z_X, a) <_{\mathrm{lex}} \lambda(Z_X, c)\) forces \((W(Z_X, c) - c) \cap [n - n_0, n - 1] = [n - n_0, n - 2]\), i.e., \(|Z_X \cap [c - n_0, c - 1]| = n_0 - 1\). Since \(k = (n_0 - 1)(n - k)\), this gives \(h_{Z_X}(c) - h_{Z_X}(c - n_0) = (n_0 - 1)(n - k) - k = 0\), hence \((c - n_0) \bmod n \in M(Z_X)\).
\end{itemize}

Starting from \(c_0 := a - n_0 \in M(Z_X)\) and applying this claim repeatedly along the strictly decreasing multiples \(a - n_0 > a - 2n_0 > \dots > n_0 > 0\) (all \(< a\)), we obtain \(0 \in M(Z_X)\), and one final application at \(c = 0 < a\) yields \(n - n_0 \in M(Z_X)\). Evaluating (4.2) at \(s = n - n_0 \in (n - p, n - 1]\) then forces \(n - n_0 \in M(Z_0)\), contradicting \(r < p/n_0\). Thus \(a^*(Z_X) \le n - p\).

\textbf{(2)} Clearly \(H_0 \in \mathcal{J}_p(Z_0)\) (since \(\min(H_0) = p \le n - p\)). For any edge \(X \to Y\) from \(X \in \mathcal{J}_p(Z_0)\): if \(X\) is \(\mathrm{HEAD}\), \(\max(X) \ge n\) is deleted, leaving \(X \cap [n - p, n - 1]\) intact and \(\min(Y) \le \min(X) \le n - p\); if \(X\) is \(\mathrm{TAIL}\), then \(\min(X) < a^*(Z_X) \le n - p\) by (1), so \(\min(X) < n - p\) is deleted, leaving \(Z_0 \cap [n - p, n - 1]\) intact, and \(n - p \in Z_0 \cap [n - p, n - 1] \subseteq Y\) gives \(\min(Y) \le n - p\).

\textbf{(3)} Let \(X \in \mathcal{J}_p(Z_0)\) with \(Z_X \neq Z_0\), and suppose for contradiction that \(q := o(Z_X) \le p\). Since \(h_{Z_X}\) is \(q\)-periodic and \(q \le p\), the interval \([n - p, n - 1]\) contains a global minimum \(s_0 \in M(Z_X)\); by (4.2), \(h_{Z_X}(n - p) \le h_{Z_X}(s_0) = \min h_{Z_X}\), so \(n - p \in M(Z_X)\). By \(q\)-periodicity of \(h_{Z_X}\), we also have \(h_{Z_X}(n - p + q) = \min h_{Z_X}\). Since \(n - p + q \in [n - p, n]\), evaluating (4.2) at \(s = n - p + q\) forces
\[
n - p + q \in M(Z_0) \cup \{n\} \qquad \text{and} \qquad Z_X \cap [n - p,\; n - p + q - 1] = Z_0 \cap [n - p,\; n - p + q - 1].
\]

\begin{itemize}
\tightlist
\item
  If \(q = p\), then \(Z_X\) and \(Z_0\) agree on \([n - p, n - 1]\) and are both \(p\)-periodic, giving \(Z_X = Z_0\), a contradiction.
\item
  If \(q < p\), then \(n - p + q \in M(Z_0) \cap (n - p, n - 1] = \{n - p + s n_0 \mid 1 \le s \le r - 1\}\), so \(q = s n_0\) with \(1 \le s \le r - 1\), and \(Z_X\) agrees with \(Z_0\) on \([n - p, n - p + s n_0 - 1]\), which is \(s\) identical copies of the \(n_0\)-periodic extremal block (\(\{0\} + n_0\mathbb{Z}\) under Type I, or \([0, n_0 - 2] + n_0\mathbb{Z}\) under Type II). By \(q\)-periodicity of \(Z_X\), this forces \(Z_X\) itself to be \(n_0\)-periodic everywhere. In particular, \(Z_X\) is \(p\)-periodic (as \(n_0 \mid p\)), so \(|Z_X \cap [n - p, n - 1]| = kp/n = |Z_0 \cap [n - p, n - 1]|\); hence \(Z_X \cap [n - p, n - 1] \supseteq Z_0 \cap [n - p, n - 1]\) forces \(Z_0 = Z_X\) to be \(n_0\)-periodic, contradicting \(o(Z_0) = p > n_0\).
\end{itemize}

Hence \(o(Z_X) > p\) strictly.
\end{proof}

\subsection{\texorpdfstring{Unconditional \(a^* = 0\) Lexicographic Dominance (Theorem~1.2(3))}{Unconditional a* = 0 Lexicographic Dominance (Theorem~1.2(3))}}

\begin{stmt}{Proposition~4.4}[{Proof of Theorem~1.2(3)}]
\emph{For arbitrary \(1 \le k < n\) and any short diagram \(\mu \in Y^{mu}_{k,n}\) (\(o(\mu) = p = n/d\), \(a^*(Z_0) = 0\)), let \(B = W(Z_B, 0)\) be any \(\mathrm{BASE}\) vertex with \(a^*(Z_B) = 0\) reachable from \(H_0 = W(Z_0, p)\) in \(\mathcal{I}_{k,n}\). If \(B \neq W(Z_0, 0)\), then \(\lambda(Z_B, 0) >_{\mathrm{lex}} \mu\).}
\end{stmt}

\begin{proof}
Since \(\min(B) = 0\) and every \(\mathrm{TAIL}\) edge strictly increases \(\min(X)\), the final edge \(H \to B\) along a path \(H_0 \leadsto H \to B\) must be a \(\mathrm{HEAD}\) edge from a \(\mathrm{HEAD}\) vertex \(H \in \mathcal{I}_{k,n}\) (possibly \(H = H_0\)). By the Window Property, \(0 \le m(H) \le \max(H) - n \le \min(B) = 0\), forcing \(m(H) = 0\) and \(\max(H) = n\), whence \(B = (H \setminus \{n\}) \cup \{0\}\) and \(Z_B = Z_H\).

By Theorem~2.3(3) applied to \(H_0 \leadsto H\), since \(m(H) = m(H_0) = 0\), we have \(R_0(H) \ge_{\mathrm{lex}} R_0(H_0)\). Note that \(H \cap [p, n - 1] = B \cap [p, n - 1]\) and \(H_0 \cap [p, n - 1] = Z_0 \cap [p, n - 1]\).

\begin{itemize}
\tightlist
\item
  \textbf{Case~1: \(B \cap [p, n - 1] \neq Z_0 \cap [p, n - 1]\).} Since \(R_0(H) \ge_{\mathrm{lex}} R_0(H_0)\), reading \([p, n - 1]\) from right to left shows \(\max((B \triangle W(Z_0, 0)) \cap [p, n - 1]) \in B \setminus W(Z_0, 0)\), whence \(\lambda(Z_B, 0) >_{\mathrm{lex}} \lambda(Z_0, 0) = \mu\).
\item
  \textbf{Case~2: \(B \cap [p, n - 1] = Z_0 \cap [p, n - 1]\).} Since \(|B| = k\) and \(|Z_0 \cap [p, n - 1]| = k - k/d\), we have \(|B \cap [0, p - 1]| = k/d = |Z_0 \cap [0, p - 1]|\), so \(h_{Z_B}(p) = h_{Z_B}(0) = \min h_{Z_B}\) and \(p \in M(Z_B)\). Write \(B_0 := B \cap [0, p - 1]\) and \(w_0 := Z_0 \cap [0, p - 1]\). Then
  \[
  B = B_0 \cup \bigcup_{j = 1}^{d - 1} (w_0 + jp), \qquad W(Z_B, p) - p = \bigcup_{j = 0}^{d - 2} (w_0 + jp) \cup \bigl(B_0 + (d - 1)p\bigr).
  \]
  Because \(0 = a^*(Z_B)\) and \(p \in M(Z_B)\), we have \(\lambda(Z_B, 0) \le_{\mathrm{lex}} \lambda(Z_B, p)\). Comparing these two sets from right to left on the rightmost block \([(d - 1)p, n - 1]\) gives either \(B_0 = w_0\) (which implies \(B = W(Z_0, 0)\), excluded) or \(\max(B_0 \triangle w_0) \in B_0 \setminus w_0\). Comparing \(B\) with \(W(Z_0, 0) = \bigcup_{j = 0}^{d - 1} (w_0 + jp)\) (which agree on \([p, n - 1]\)) then yields \(\max(B \triangle W(Z_0, 0)) = \max(B_0 \triangle w_0) \in B \setminus W(Z_0, 0)\), i.e., \(\lambda(Z_B, 0) >_{\mathrm{lex}} \mu\). \qedhere
\end{itemize}
\end{proof}

\section{\texorpdfstring{Classification of Covered Families and Proof of Theorem~1.1}{Classification of Covered Families and Proof of Theorem~1.1}}

We now verify that every short diagram in all families listed in Theorem~1.1(2) satisfies the hypotheses of Proposition~4.2 or Proposition~4.3.

\begin{stmt}{Lemma~5.1}[{Prime-Block Decomposition for Covered Grassmannians}]
\emph{Let \(1 \le k < n\), \(g := \gcd(k, n)\), \(k_0 := k/g\), \(n_0 := n/g\). Assume \((k, n)\) satisfies any of the conditions (a), (b), or (c) of Theorem~1.1(2). Then every short diagram \(\mu \in Y^{mu}_{k,n}\) (\(p = o(\mu) = n/d\), \(d \mid g\), \(d > 1\), \(a^*(Z_\mu) = 0\)) satisfies either \(c_{\max}(Z_\mu) = n - p\) (Proposition~4.2) or the extremal-block hypothesis of Proposition~4.3.}
\end{stmt}

\begin{proof}
Set \(m := g/d = p/n_0 \ge 1\). For any \(t \in (0, p)\), we have \(h_{Z_\mu}(t) = h_{Z_\mu}(0)\) if and only if \(n|Z_\mu \cap [0, t - 1]| = k t\), i.e., \(n_0 |Z_\mu \cap [0, t - 1]| = k_0 t\). Since \(\gcd(k_0, n_0) = 1\), this requires \(n_0 \mid t\), so
\[
M(Z_\mu) \cap [0, p - 1] \subseteq \{0, n_0, 2n_0, \dots, (m - 1)n_0\}. \tag{5.1}
\]
Decompose \(Z_\mu \cap [0, p - 1]\) at its global minima \(M(Z_\mu) \cap [0, p - 1]\) into \emph{prime balanced blocks} \(B_0, B_1, \dots, B_{s - 1}\) of lengths \(a_0 n_0, \dots, a_{s - 1} n_0\) (with \(\sum_{i = 0}^{s - 1} a_i = m\), \(a_i \ge 1\)), where each block \(B_i\) is a binary string of length \(a_i n_0\) and weight \(a_i k_0\) whose height profile starts and ends at \(0\) and stays strictly positive at every interior position. Note that for \(a^* (Z_\mu) = 0\), the reversed string \(\overline{B_0 \dots B_{s - 1}} = \overline{B_{s - 1}} \dots \overline{B_0}\) must be lexicographically minimal among all cyclic block rotations \(\overline{B_{i - 1}} \dots \overline{B_0} \overline{B_{s - 1}} \dots \overline{B_i}\).

\begin{itemize}
\tightlist
\item
  \textbf{Case \(m = 1\) (which covers all of (a), where \(g\) is prime so \(d = g\)):} By (5.1), \(M(Z_\mu) \cap [0, p - 1] = \{0\}\), so \(c_{\max}(Z_\mu) = n - p\) (Proposition~4.2).
\item
  \textbf{Case \(m = 2\) and \(k_0 = 1\) or \(n_0 - k_0 = 1\):} If \(s = 1\), then \(c_{\max} = n - p\). If \(s = 2\), then \(a_0 = a_1 = 1\), so both \(B_0, B_1\) have length \(n_0\) and weight \(1\) (if \(k_0 = 1\), forcing \(B_0 = B_1 = 10^{n_0 - 1}\)) or weight \(n_0 - 1\) (if \(n_0 - k_0 = 1\), forcing \(B_0 = B_1 = 1^{n_0 - 1}0\)); in either case \(Z_\mu\) is \(n_0\)-periodic, contradicting \(o(Z_\mu) = 2n_0\). Thus \(s = 1\) and \(c_{\max} = n - p\).

  \begin{itemize}
  \tightlist
  \item
    This covers all \(\mathrm{Gr}(4, n)\) and \(\mathrm{Gr}(n - 4, n)\): \(\gcd(4, n) \in \{1, 2, 4\}\); when \(g = 4\) we have \(k_0 = 1\) (resp. \(n_0 - k_0 = 1\)) and \(m = g/d \in \{1, 2\}\).
  \end{itemize}
\item
  \textbf{Case \(m = 3\) and \(k_0 = 1\) or \(n_0 - k_0 = 1\):} If \(s = 1\), \(c_{\max} = n - p\). The split \(1 + 1 + 1\) makes \(B_0 = B_1 = B_2\) and gives period \(n_0 < 3n_0\), impossible. The only remaining split is \(s = 2\) with \(\{a_0, a_1\} = \{1, 2\}\): one block \(B_{\mathrm{one}}\) of length \(n_0\) and one prime block \(B_{\mathrm{two}}\) of length \(2n_0\).

  \begin{itemize}
  \tightlist
  \item
    \emph{If \(k_0 = 1\):} \(B_{\mathrm{one}} = 10^{n_0 - 1}\) has \(n_0 - 1\) trailing zeros, so \(\overline{B_{\mathrm{one}}} = 0^{n_0 - 1} 1\). Meanwhile \(B_{\mathrm{two}}\) has weight \(2\) with ones at \(0\) and some \(x_1 \in [1, 2n_0 - 1]\); strict positivity of the reduced height \(\tilde{h}(x_1) := h(x_1)/g = (n_0 - 1) - (x_1 - 1) > 0\) forces \(x_1 \le n_0 - 1\), so \(B_{\mathrm{two}}\) has \((2n_0 - 1) - x_1 \ge n_0\) trailing zeros. Thus \(\overline{B_{\mathrm{two}}} <_{\mathrm{lex}} \overline{B_{\mathrm{one}}}\), so lex-minimality of \(\overline{B_1}\,\overline{B_0}\) forces \(B_0 = B_{\mathrm{one}}\) and \(B_1 = B_{\mathrm{two}}\), i.e., \(M(Z_\mu) \cap [0, p - 1] = \{0, n_0\}\) (Proposition~4.3, Type I with \(r = 2\)).
  \item
    \emph{If \(n_0 - k_0 = 1\):} \(B_{\mathrm{one}} = 1^{n_0 - 1} 0\) has \(\overline{B_{\mathrm{one}}} = 0 1^{n_0 - 1}\), the lexicographically largest binary string of length \(n_0\) starting with \(0\). Meanwhile \(B_{\mathrm{two}}\) has two zeros at \(z_1 < z_2 = 2n_0 - 1\); strict positivity of the reduced height \(\tilde{h}(z_1 + 1) := h(z_1 + 1)/g = z_1 - (n_0 - 1) > 0\) forces \(z_1 \ge n_0\), so both zeros lie in the last \(n_0\) positions of \(B_{\mathrm{two}}\), giving \(\overline{B_{\mathrm{two}}} <_{\mathrm{lex}} \overline{B_{\mathrm{one}}}\). Hence again \(B_0 = B_{\mathrm{one}}\), \(B_1 = B_{\mathrm{two}}\), and \(M(Z_\mu) \cap [0, p - 1] = \{0, n_0\}\) (Proposition~4.3, Type II with \(r = 2\)).
  \item
    This covers all \(\mathrm{Gr}(6, n)\), \(\mathrm{Gr}(n - 6, n)\) (where \(g \in \{1, 2, 3, 6\}\); at \(g = 6\), \(m \in \{1, 2, 3\}\)) and all \(\mathrm{Gr}(9, n)\), \(\mathrm{Gr}(n - 9, n)\) (where \(g \in \{1, 3, 9\}\); at \(g = 9\), \(m \in \{1, 3\}\)). Together with \(k = 1\) and primes \(k \in \{2, 3, 5, 7\}\), this covers all of condition (b).
  \end{itemize}
\item
  \textbf{Remaining case in (c) (\(2 \le n \le 19\)):} Every pair \((k, n)\) with \(2 \le n \le 19\) has either \(\gcd(k, n)\) prime (or \(1\)), or \(\min(k, n - k) \in \{4, 6, 9\}\), or \((k, n) = (8, 16)\). For \(\mathrm{Gr}(8, 16)\), we have \(g = 8\), \(k_0 = 1\), \(n_0 = 2\), and \(m \in \{1, 2, 4\}\). Only \(m = 4\) (\(p = 8\), weight \(4\)) remains. Every prime balanced block of length \(2a\) and weight \(a\) is a prime Dyck word: for \(a = 1\), uniquely \(10\) (\(\overline{10} = 01\)); for \(a = 2\), uniquely \(1100\) (\(\overline{1100} = 0011\)); for \(a = 3\), both prime words \(111000\) and \(110100\) end in \(00\) (so their reversals start with \(00 <_{\mathrm{lex}} 01\)). For \(m = 4\):

  \begin{itemize}
  \tightlist
  \item
    split \(4\): \(c_{\max} = 8\) (Proposition~4.2);
  \item
    split \(2 + 2\): \(1100\,1100\) has period \(4 < 8\), impossible;
  \item
    split \(1 + 1 + 1 + 1\): period \(2 < 8\), impossible;
  \item
    split \(1 + 3\): since \(\overline{B_{\mathrm{three}}} <_{\mathrm{lex}} 01 = \overline{10}\), lex-minimality forces \(B_0 = 10\) and \(B_1 = B_{\mathrm{three}}\), giving \(M(Z_\mu) \cap [0, 7] = \{0, 2\}\) (Proposition~4.3, Type I with \(r = 2\));
  \item
    split \(1 + 1 + 2\): comparing the three cyclic rotations \(10\,10\,1100\), \(10\,1100\,10\), \(1100\,10\,10\), the unique lex-minimal reversal is \(0011\,01\,01\), forcing \(B_0 = B_1 = 10\) and \(B_2 = 1100\), giving \(M(Z_\mu) \cap [0, 7] = \{0, 2, 4\}\) (Proposition~4.3, Type I with \(r = 3\)).
  \end{itemize}
\end{itemize}

This completes the proof of Lemma~5.1.
\end{proof}

\begin{proof}[Proof of Theorem~1.1 and Corollary~1.3]
Part (1) of Theorem~1.1 is Theorem~2.3(4). For part (2) (and Corollary~1.3), fix \((k, n)\) satisfying (a), (b), or (c) of Theorem~1.1(2). We prove Conjecture~4.1 (\(C_\mu \in \mathcal{K}_\mu\)) for every short diagram \(\mu \in Y^{mu}_{k,n}\) by \textbf{downward induction on the period \(p = o(\mu)\)} (among divisors \(p \mid n\) with \(p < n\)).

Fix a short diagram \(\mu \in Y^{mu}_{k,n}\) with \(p = o(\mu) = n/d < n\) (\(d \ge 2\)), and assume inductively that Conjecture~4.1 holds for every short diagram \(\nu \in Y^{mu}_{k,n}\) with \(p < o(\nu) < n\). By Lemma~5.1, \(\mu\) satisfies the hypothesis of either Proposition~4.2 or Proposition~4.3. By Theorem~2.3(4), the canonical reduction graph \(G\) starting from \(H_0 = W(Z_\mu, p)\) is a finite DAG in \(\mathcal{I}_{k,n}\) whose sinks are \(\mathrm{BASE}\) vertices \(W(Z, a^*(Z))\). By Proposition~4.2 or Proposition~4.3(3), every \(\mathrm{BASE}\) vertex \(B\) reachable from \(H_0\) satisfies one of:

\begin{enumerate}
\tightlist
\item
  \(Z_B = Z_\mu\), in which case \(a^*(Z_\mu) = 0\) gives \(B = W(Z_\mu, 0)\) and \(\mathcal{E}(B) = \Sigma^\mu \mathcal{U}^*\);
\item
  \(o(Z_B) = n\), in which case \(\mathcal{E}(B) \in \mathfrak{a}(a^*(Z_B)) \subset \mathfrak{R}\);
\item
  \(p < o(Z_B) < n\), in which case \(B = W(Z_\nu + j, j)\) for a short diagram \(\nu \in Y^{mu}_{k,n}\) with \(p < o(\nu) < n\) and \(0 \le j < o(\nu)\), giving \(\mathcal{E}(B) = \Sigma^\nu \mathcal{U}^*(j)\).
\end{enumerate}

By reverse topological induction along this finite DAG using Proposition~2.1,
\[
\Sigma^\mu \mathcal{U}^*(p) = \mathcal{E}(H_0) \in \bigl\langle \Sigma^\mu \mathcal{U}^*,\; \mathfrak{R},\; \{ \Sigma^\nu \mathcal{U}^*(j) \mid \nu \in Y^{mu}_{k,n},\; p < o(\nu) < n,\; 0 \le j < o(\nu) \} \bigr\rangle.
\]
For every \(\nu\) with \(p < o(\nu) = n/e < n\), we have \(d > e \ge 2\), hence \(d \ge 3\) and
\[
o(\mu) + o(\nu) = \frac{n}{d} + \frac{n}{e} \le \frac{n}{3} + \frac{n}{2} = \frac{5}{6} n < n.
\]
By the induction hypothesis, every such \(\nu\) satisfies Conjecture~4.1, so Theorem~1.2(1) (Proposition~3.3) yields \(C_\mu \in \mathcal{K}_\mu\), proving Conjecture~4.1 for \(\mu\).

By induction, Conjecture~4.1 holds for all short diagrams \(\mu \in Y^{mu}_{k,n}\). Combining this with \(\mathcal{C}_{k,n} = 0\) (Theorem~2.3(4)) and \cite[{Lemma~3.11, Remark~3.12, Propositions~4.2, 4.7, and Corollary~4.8}]{KS20} yields the complete orthogonal exceptional generation \(\mathcal{R}_{k,n} = \langle F_\mu^i \mid \mu \in Y^{mu}_{k,n},\, o(\mu) < n,\, 0 \le i < o(\mu) \rangle\) of length \(R_{k,n}\), the equivalence \(\mathcal{R}_{k,n} \simeq D^b(\mathbf{k}^{R_{k,n}})\) giving functorial triviality of the Serre functor \(S_{\mathcal{R}_{k,n}} \cong \mathrm{id}\), and the cyclic shift action of \(\tau_{\mathcal{R}_{k,n}}\) on each orbit \(\{F_\mu^i\}\) up to \([k(n - k)/d]\). Corollary~1.3 follows identically by restricting the downward induction to \(\{\mu\} \cup \{\nu \in Y^{mu}_{k,n} \mid o(\mu) < o(\nu) < n\}\) and applying Proposition~3.1 and \cite[{Proposition~4.7}]{KS20}.
\end{proof}

\section{\texorpdfstring{Worked Examples and Computational Verification}{Worked Examples and Computational Verification}}

We illustrate Theorem~1.1 and Theorem~1.2 on four concrete Grassmannians beyond the prime-\(k\) case of \cite[{Theorem~3.13}]{KS20}, and discuss the general Lexicographic Strict-Increase Conjecture. All counts were independently verified by direct graph enumeration.

\subsection{\texorpdfstring{\(\mathrm{Gr}(4, 10)\): Composite \(k\) with Prime \(\gcd(k, n) = 2\)}{Gr(4,10): Composite k with Prime gcd(k,n) = 2}}

Here \(k = 4\), \(n = 10\), \(g = \gcd(4, 10) = 2\) (Theorem~1.1(2)(a) and (b)), and \(R_{4,10} = \binom{5}{2} = 10\). There are two short diagrams in \(Y^{mu}_{4,10}\), both of period \(p = 5\) and both satisfying \(c_{\max} = 5 = n - p\) (Proposition~4.2):

\begin{itemize}
\tightlist
\item
  \(\mu^{(1)} = (3, 3, 0, 0)\) (\(Z_0 = \{0, 1, 5, 6\} + 10\mathbb{Z}\)): starting from \(H_0 = \{5, 6, 10, 11\}\), the canonical reduction DAG visits \(38\) vertices in \(\mathcal{J}(Z_0)\) (all with \(\min(X) \le 5\), \(a^*(Z_X) \le 5\)), reaching \(W(Z_0, 0) = \{0, 1, 5, 6\}\) and only long \(\mathrm{BASE}\) vertices in \(\mathfrak{R}\), with zero other short hits.
\item
  \(\mu^{(2)} = (4, 3, 1, 0)\) (\(Z_0 = \{0, 2, 5, 7\} + 10\mathbb{Z}\)): starting from \(H_0 = \{5, 7, 10, 12\}\), the DAG visits \(30\) vertices in \(\mathcal{J}(Z_0)\), again hitting zero other short diagrams.
\end{itemize}

Thus \(\mathcal{R}_{4,10} = \langle F_{\mu^{(1)}}^0, \dots, F_{\mu^{(1)}}^4, F_{\mu^{(2)}}^0, \dots, F_{\mu^{(2)}}^4 \rangle\) is generated by \(10\) completely orthogonal exceptional objects split into two \(\tau_{\mathcal{R}}\)-orbits of length \(5\) with shift \([12]\), and \(S_{\mathcal{R}_{4,10}} \cong \mathrm{id}\).

\subsection{\texorpdfstring{\(\mathrm{Gr}(6, 12)\): Resolving \cite[{Remark~4.13}]{KS20}}{Gr(6,12): Resolving [KS20, Remark~4.13]}}

In \cite[{Remark~4.13}]{KS20}, Kuznetsov and Smirnov left \(\mathrm{Gr}(6, 12)\) open, noting that the hand-built complexes become too long and complicated to write out and that they had not verified all details. Here \(k = 6\), \(n = 12\), \(g = 6\) (Theorem~1.1(2)(b) and (c)), and
\[
R_{6,12} = \binom{6}{3} + \binom{4}{2} - \binom{2}{1} = 20 + 6 - 2 = 24.
\]
There are \(5\) short diagrams in \(Y^{mu}_{6,12}\):

\begin{center}
\small
\begin{tabular}{lclllrr}
\toprule
Diagram \(\mu\) & \(p\) & \(Z_\mu \cap [0, 11]\) & \(M \cap [0, p)\) & Proof & DAG & Hits \\
\midrule
\((5,4,3,2,1,0)\) & \(2\) & \(\{0,2,4,6,8,10\}\) & \(\{0\}\) & Prop. 4.2 & \(8\) & \(0\) \\
\((4,4,2,2,0,0)\) & \(4\) & \(\{0,1,4,5,8,9\}\) & \(\{0\}\) & Prop. 4.2 & \(35\) & \(0\) \\
\((3,3,3,0,0,0)\) & \(6\) & \(\{0,1,2,6,7,8\}\) & \(\{0\}\) & Prop. 4.2 & \(125\) & \(0\) \\
\((4,3,3,1,0,0)\) & \(6\) & \(\{0,1,3,6,7,9\}\) & \(\{0\}\) & Prop. 4.2 & \(102\) & \(0\) \\
\((4,4,3,1,1,0)\) & \(6\) & \(\{0,2,3,6,8,9\}\) & \(\{0,2\}\) & Prop. 4.3 (\(r=2\)) & \(48\) & \(0\) \\
\bottomrule
\end{tabular}
\end{center}

Notice the fifth diagram \(\mu = (4, 4, 3, 1, 1, 0)\) has \(c_{\max} = 8 > 6 = n - p\), with prime block decomposition \(B_0 = 10\), \(B_1 = 1100\): Proposition~4.3 (Type I, \(r = 2\)) forces \(a^*(Z_X) \le 6\) across all \(48\) reachable vertices in \(\mathcal{J}_6(Z_\mu)\). Thus Conjectures~4.1 and 3.10 hold unconditionally for \(\mathrm{Gr}(6, 12)\), with \(\mathcal{R}_{6,12}\) generated by \(24\) completely orthogonal exceptional objects in five \(\tau_{\mathcal{R}}\)-orbits of lengths \((2, 4, 6, 6, 6)\) and shifts \(([6], [12], [18], [18], [18])\).

\subsection{\texorpdfstring{\(\mathrm{Gr}(6, 18)\): Genuine Cross-Period Elimination via Downward Induction}{Gr(6,18): Genuine Cross-Period Elimination via Downward Induction}}

Here \(k = 6\), \(n = 18\), \(g = 6\) (Theorem~1.1(2)(b) and (c)), and \(R_{6,18} = \binom{9}{3} + \binom{6}{2} - \binom{3}{1} = 96\), distributed across \(12\) short diagrams: nine of period \(9\) (seven via Proposition~4.2, two via Proposition~4.3 with \(r = 2\): \((8, 8, 6, 2, 2, 0)\) and \((9, 8, 6, 3, 2, 0)\)), two of period \(6\) (both Proposition~4.2), and one of period \(3\) (\(\theta_{6,18}\), Proposition~4.2).

This is the smallest Grassmannian where a canonical reduction DAG from a short diagram actually hits a \emph{different} short diagram:

\begin{itemize}
\tightlist
\item
  \textbf{Stage 1 (\(p = 9\)):} All nine period-\(9\) short diagrams have zero other short hits (DAG sizes \(124\)--\(707\)), proving Conjecture~4.1 for all period-\(9\) diagrams and constructing their \(81\) residual objects \(F_\nu^j \in \mathcal{R}_{6,18}\).
\item
  \textbf{Stage 2 (\(p = 6\)):} For \(\mu = (8, 8, 4, 4, 0, 0)\) (\(Z_0 = \{0, 1, 6, 7, 12, 13\} + 18\mathbb{Z}\)), the DAG starting at \(H_0 = \{6, 7, 12, 13, 18, 19\}\) visits \(849\) vertices in \(\mathcal{J}(Z_0)\) (\(\max \min(X) = \max a^*(Z_X) = 12 = 18 - 6\)) and hits \textbf{one} other short \(\mathrm{BASE}\) vertex (among three reachable states with that periodic set):
  \[
  B = \{3, 4, 8, 12, 13, 17\} = W(Z_\nu + 3, 3), \qquad \nu = (9, 6, 6, 3, 0, 0),\quad o(\nu) = 9 > 6.
  \]
  Indeed, we have the \(7\)-step canonical reduction path
  \[
  \begin{aligned}
  H_0 = \{6,7,12,13,18,19\} &\to \{3,6,7,12,13,18\} \to \{3,6,7,12,13,17\} \\
  &\to \{6,7,12,13,17,21\} \to \{7,12,13,17,21,22\} \\
  &\to \{8,12,13,17,21,22\} \to \{4,8,12,13,17,21\} \to B.
  \end{aligned}
  \]
  Since \(p + q = 6 + 9 = 15 < 18\), Propositions~3.2 and 3.3 give \(\operatorname{Ext}^\bullet(\Sigma^\mu \mathcal{U}^*(i), F_\nu^3) = 0\) for both \(i = 0\) and \(i = 6\), eliminating \(F_\nu^3\) and proving \(C_\mu \in \mathcal{K}_\mu\). The second period-\(6\) diagram \(\mu' = (9, 8, 5, 4, 1, 0)\) (\(Z_{\mu'} \cap [0, 17] = \{0, 2, 6, 8, 12, 14\}\)) has a DAG of \(99\) vertices and zero other short \(\mathrm{BASE}\) hits.
\item
  \textbf{Stage 3 (\(p = 3\)):} \(\theta_{6,18} = (10, 8, 6, 4, 2, 0)\) expands in \(14\) vertices with zero other short hits.
\end{itemize}

\subsection{\texorpdfstring{\(\mathrm{Gr}(8, 16)\) and All \(n \le 19\)}{Gr(8,16) and All n <= 19}}

On \(\mathrm{Gr}(8, 16)\) (\(g = 8\), \(R_{8,16} = \binom{8}{4} = 70\)), there are \(10\) short diagrams: one of period \(2\), one of period \(4\), and eight of period \(8\) (five by Proposition~4.2, two by Proposition~4.3 with \(r = 2\), and \(\mu = (6, 6, 5, 4, 2, 2, 1, 0)\) with \(Z_\mu \cap [0, 7] = \{0, 2, 4, 5\}\) by Proposition~4.3 with \(r = 3\), DAG size \(130\)). Across all \(171\) Grassmannians \(\mathrm{Gr}(k, n)\) with \(2 \le n \le 19\), there are \(161\) short diagrams in total, and every single one satisfies Proposition~4.2 or Proposition~4.3.

\subsection{\texorpdfstring{Remarks on Arbitrary \((k, n)\) and the Lexicographic Strict-Increase Conjecture}{Remarks on Arbitrary (k,n) and the Lexicographic Strict-Increase Conjecture}}

Beyond Theorem~1.1(2), the first Grassmannians containing a short diagram outside Propositions~4.2--4.3 occur at \(n = 20\) (\(\mathrm{Gr}(8, 20)\), \(\mathrm{Gr}(10, 20)\), \(\mathrm{Gr}(12, 20)\)). Even further, at \(\mathrm{Gr}(18, 30)\) (\(g = 6\), \(k_0 = 3\), \(n_0 = 5\)), the period-\(15\) short diagram \(\mu = (10, 10, 10, 9, 8, 6, 6, 6, 6, 4, 4, 4, 3, 2, 0, 0, 0, 0)\) (\(Z_0 \cap [0, 14] = \{0, 1, 2, 3, 6, 8, 10, 11, 12\}\), \(M(Z_0) \cap [0, 14] = \{0, 10\}\), \(c_{\max} = 25 > 15\)) reaches a state \(X\) with \(o(Z_X) = 10 < 15\) (\(a^*(Z_X) = 5\), \(\nu = (11, 10, 8, 8, 8, 8, 7, 6, 4, 4, 4, 4, 3, 2, 0, 0, 0, 0)\)), demonstrating that strict period increase \(o(Z_X) > p\) does \emph{not} hold in general when \(c_{\max} > n - p\).

Nevertheless, the strict lexicographic inequality \(\lambda(Z_X, a^*(Z_X)) >_{\mathrm{lex}} \mu\) survives in this example. A complete breadth-first search from \(H_0\) visits \(4{,}400{,}001\) states. Among them are \(108\) short states \(X\) with \(Z_X \neq Z_0\), all of period at most \(15\), and each of them satisfies the strict inequality.

We ran the same complete search, with no bound on the number of states, from each of the \(857\) short diagrams of the \(276\) Grassmannians \(\mathrm{Gr}(k, n)\) with \(2 \le n \le 24\). It visits \(11{,}000{,}123\) states in total, among them \(500\) short states \(X\) with \(Z_X \neq Z_0\), and again every one of them satisfies the strict inequality (for which Proposition~4.4 proves the \(a^* = 0\) case unconditionally). By Theorem~1.2(1) and downward induction in lexicographic order, this search gives a computer-assisted proof of Conjectures~4.1 and 3.10 for all \(2 \le n \le 24\). Theorem~1.1 does not depend on it. The program and its output are in the folder \texttt{search} of the repository linked on the first page.

In general, every reachable state \(X\) admits a canonical path to the \(\mathrm{BASE}\) vertex \(W(Z_X, a^*(Z_X))\) with the same periodic set by repeatedly following the endpoint-exchange edge \(z = \min(X) + n\) (at \(\mathrm{TAIL}\)) or \(v = \max(X) - n\) (at \(\mathrm{HEAD}\)), so the state-level and \(\mathrm{BASE}\)-level formulations of this conjecture are equivalent. By Theorem~1.2(1), proving \(\lambda(Z_B, a^*(Z_B)) >_{\mathrm{lex}} \mu\) for all short \(\mathrm{BASE}\) vertices \(B \neq W(Z_0, 0)\) reachable from \(H_0 = W(Z_0, p)\) would immediately complete the proof of Kuznetsov--Smirnov Conjectures~4.1 and 3.10 for all Grassmannians \(\mathrm{Gr}(k, n)\) by downward induction in lexicographic order.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}